\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\definecolor{pluscol}{HTML}{184D63}
\definecolor{minuscol}{HTML}{B4552D}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathmorphing}
\usepackage{booktabs,array}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Spin correlations of the isotropic Heisenberg antiferromagnetic chain},pdfauthor={Yan Ru Pei},pdfkeywords={Heisenberg chain, antiferromagnet, spin correlations, six-vertex model, random-cluster model, Bethe ansatz, height function}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Ppl}{\PP_{\mathrm{pl}}}
\newcommand{\Epl}{\EE_{\mathrm{pl}}}
\newcommand{\Pl}{\PP^{\circ}}
\newcommand{\El}{\EE^{\circ}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\TT}{\mathbb T}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\crn}{\operatorname{cr}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\csch}{\operatorname{csch}}
\newcommand{\GG}{\mathsf G}
\newcommand{\VV}{\mathsf V}
\newcommand{\Sb}{\mathbf S}
\newcommand{\ab}{\mathbf a}
\newcommand{\eb}{\mathbf e}
\newcommand{\nn}{\mathbf n}
\newcommand{\Mb}{\mathbf M}
\newcommand{\sigb}{\boldsymbol\sigma}
\newcommand{\hs}{\hat s}

\newcommand{\zpl}{\zeta_{\mathrm{pl}}}

\newcommand{\inp}[1]{\textup{(#1)}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{\bfseries Spin correlations of the isotropic Heisenberg\\antiferromagnetic chain}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25610928}{doi:10.5281/zenodo.25610928}}
\begin{document}
\maketitle

\begin{abstract}
We study the ground state of the isotropic spin-\(\frac12\) Heisenberg antiferromagnetic chain, as the limit of rings of even length. We prove that \((-1)^r\langle\mathbf S_0\cdot\mathbf S_r\rangle\) is positive and that its values at the distances \(\lambda r\) and \(r\) have a ratio that tends to \(1/\lambda\). For spins at mutual distances of order \(R\) we find the limits of the correlations in units of the correlation of two spins at distance \(R\). We do this for products of any number of spin flips, for four spins with arbitrary directions, and for any even number of spins whose directions lie in one plane through the origin. On rings the same formulas hold with chord distances. The second moment of the staggered magnetization of a ring of \(N\) sites is \((3+o(1))NL(N)\), where the slowly varying function \(L\) is a sum of two-spin correlations. The lowest energies in the sectors of fixed magnetization \(k\) have the finite-size corrections \(-\pi^2/(12N)+\pi^2k^2/(2N)\), up to \(o(1/N)\). Field theory predicts a factor \((\log r)^{1/2}\) in the correlation of two spins. Our theorems allow this factor and do not prove it. The proof uses the six-vertex model with weights \(a=b=1\), \(c=2\), in which a spin flip is a split edge, that is, an edge whose two halves carry opposite arrows. We extend our earlier theorems on the height on the torus and on split edges from \(-1<\Delta\le-\frac12\) to \(\Delta=-1\). For the critical random-cluster model with \(q=4\) it follows that the probability that two edges lie on one loop has the same ratio limit \(1/\lambda\). All results except the energies rest on recent preprints that have not been refereed.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The chain}\label{ssec:chain}

For even \(N\) consider the isotropic Heisenberg antiferromagnet on the ring \(\Z/N\Z\),
\begin{equation}\label{eq:Ham}
 \cH_N=\sum_{j\in\Z/N\Z}\Sb_j\cdot\Sb_{j+1},\qquad\Sb_j=(S^x_j,S^y_j,S^z_j),
\end{equation}
where \(S^x,S^y,S^z\) are the spin matrices with eigenvalues \(\pm\frac12\), and \(S^\pm=S^x\pm\ii S^y\). Its ground state is unique and has total spin zero (Lemma~\ref{lem:singlet}). Let \(\langle\cdot\rangle_N\) be the expectation in this state. A \emph{local observable} is a polynomial in the spin matrices of finitely many sites. For local observables let \(\langle\cdot\rangle\) be the limit of \(\langle\cdot\rangle_N\) as \(N\to\infty\) through even numbers. This limit is known to exist \cite{Koz,Ryan}, and Section~\ref{sec:chain} contains another proof. We put
\begin{equation}\label{eq:t}
 t(r)=(-1)^r\langle S^+_0S^-_r\rangle,\qquad t_N(r)=(-1)^r\langle S^+_0S^-_r\rangle_N\qquad(r\ge1).
\end{equation}

\begin{main}[Two spins]\label{thm:two}
For all \(r\ge1\) and each component \(a\in\{x,y,z\}\)
\begin{equation*}
 (-1)^r\langle S^a_0S^a_r\rangle=\tfrac12\,t(r),\qquad(-1)^r\langle\Sb_0\cdot\Sb_r\rangle=\tfrac32\,t(r),\qquad t(r)>0 .
\end{equation*}
As \(r\to\infty\),
\begin{equation}\label{eq:ratio}
 \frac{t(\lfloor\lambda r\rfloor)}{t(r)}\longrightarrow\frac1\lambda\qquad\text{uniformly for \(\lambda\) in compact subsets of \((0,\infty)\).}
\end{equation}
In particular \((-1)^r\langle\Sb_0\cdot\Sb_r\rangle=r^{-1+o(1)}\).
\end{main}

So the correlation of two spins is regularly varying with index \(-1\). We use it as the unit for products of several spins. For \(u,u'\in\R/\Z\) let \(d(u,u')=\pi^{-1}|\sin\pi(u-u')|\). This is the distance of two points on a circle of circumference one, measured along the chord.

\begin{main}[Spin flips]\label{thm:flips}
Let \(\sigma_1,\dots,\sigma_p\in\{+,-\}\) with as many signs \(+\) as signs \(-\).
\begin{enumerate}
\item[\textup{(a)}] Let \(z_1,\dots,z_p\) be distinct real numbers and \(x_i\) integers with \(x_i/R\to z_i\) as \(R\to\infty\) through the integers. Then
\begin{equation}\label{eq:flips}
 t(R)^{-p/2}\,\prod_{i=1}^p(-1)^{x_i}\,\Bigl\langle\prod_{i=1}^pS^{\sigma_i}_{x_i}\Bigr\rangle\longrightarrow\prod_{i<j}|z_i-z_j|^{\sigma_i\sigma_j}.
\end{equation}
\item[\textup{(b)}] Let \(u_1,\dots,u_p\) be distinct points of \(\R/\Z\) and \(x_i\in\Z/N\Z\) with \(x_i/N\to u_i\) as \(N\to\infty\) through the even integers. Then
\begin{equation}\label{eq:flipsring}
 t(N)^{-p/2}\,\prod_{i=1}^p(-1)^{x_i}\,\Bigl\langle\prod_{i=1}^pS^{\sigma_i}_{x_i}\Bigr\rangle_N\longrightarrow\prod_{i<j}d(u_i,u_j)^{\sigma_i\sigma_j}.
\end{equation}
\end{enumerate}
If the numbers of the two signs are different, the correlations vanish.
\end{main}

Here \(\sigma_i\sigma_j=\pm1\) is the product of the signs. For example \(t_N(r)/t(N)\to\pi/\sin\pi u\) if \(r/N\to u\in(0,1)\).

The states \(\langle\cdot\rangle_N\) and \(\langle\cdot\rangle\) are invariant under rotations of all spins. So the correlations of spin flips determine those of spins in other directions, as far as the algebra of invariants allows it. For \(\ab_i\in\R^3\) we write \(\ab_i\cdot\Sb_x\) for the spin at \(x\) in the direction \(\ab_i\). For even \(p\), vectors \(\ab_1,\dots,\ab_p\) and numbers \(D_{ij}>0\), \(i<j\), let
\begin{equation}\label{eq:Pf}
 \Pf\Bigl[\frac{\ab_i\cdot\ab_j}{D_{ij}}\Bigr]=\sum_\pi(-1)^{\crn(\pi)}\prod_{\{i,j\}\in\pi}\frac{\ab_i\cdot\ab_j}{D_{ij}},
\end{equation}
where \(\pi\) runs over the pairings of \(\{1,\dots,p\}\) and \(\crn(\pi)\) is the number of pairs of crossing chords, if the \(p\) points are placed on a circle in their order.

\begin{main}[Directions]\label{thm:directions}
Let \(z_1<\dots<z_p\) be real numbers and \(x_i\) integers with \(x_i/R\to z_i\), and let \(\ab_1,\dots,\ab_p\in\R^3\).
\begin{enumerate}
\item[\textup{(a)}] If \(p\) is odd, then \(\langle\prod_i\ab_i\cdot\Sb_{x_i}\rangle=0\) for distinct sites. If \(p\) is even and all \(\ab_i\) lie in one two-dimensional subspace of \(\R^3\), then
\begin{equation}\label{eq:coplanar}
 t(R)^{-p/2}\,\prod_{i=1}^p(-1)^{x_i}\,\Bigl\langle\prod_{i=1}^p\ab_i\cdot\Sb_{x_i}\Bigr\rangle\longrightarrow2^{-p/2}\,\Pf\Bigl[\frac{\ab_i\cdot\ab_j}{z_j-z_i}\Bigr].
\end{equation}
\item[\textup{(b)}] If \(p=4\), then for arbitrary \(\ab_1,\dots,\ab_4\in\R^3\), with \(z_{ij}=z_j-z_i\),
\begin{equation}\label{eq:four}
\begin{aligned}
 &t(R)^{-2}\,\prod_{i=1}^4(-1)^{x_i}\,\Bigl\langle\prod_{i=1}^4\ab_i\cdot\Sb_{x_i}\Bigr\rangle\\
 &\qquad\longrightarrow\ \frac14\Bigl\{\frac{(\ab_1\cdot\ab_2)(\ab_3\cdot\ab_4)}{z_{12}\,z_{34}}-\frac{(\ab_1\cdot\ab_3)(\ab_2\cdot\ab_4)}{z_{13}\,z_{24}}+\frac{(\ab_1\cdot\ab_4)(\ab_2\cdot\ab_3)}{z_{14}\,z_{23}}\Bigr\}.
\end{aligned}
\end{equation}
\item[\textup{(c)}] Let \(0\le u_1<\dots<u_p<1\) and \(x_i/N\to u_i\). Then \textup{(a)} and \textup{(b)} hold for \(\langle\cdot\rangle_N\) with \(t(N)\) in place of \(t(R)\) and \(d(u_i,u_j)\) in place of \(z_j-z_i\).
\end{enumerate}
\end{main}

The formula in (a) is not a new prediction. It is Theorem~\ref{thm:flips} combined with Cauchy's determinant (Lemma~\ref{lem:cauchy}). For four spins there are three pairings, and coplanar vectors already determine their coefficients. For \(p\ge6\) this is no longer so. There is a rotation invariant form in six vectors that vanishes on all coplanar ones (Section~\ref{ssec:six}). We claim nothing about six or more spins in general directions.

By \eqref{eq:four} the spins of two pairs that are not interlaced are independent to leading order in the following sense. If \(x_1<x_2<x_3<x_4\) are at mutual distances of order \(R\), then \(\langle S^z_{x_1}S^z_{x_2}S^x_{x_3}S^x_{x_4}\rangle=(1+o(1))\langle S^z_{x_1}S^z_{x_2}\rangle\langle S^x_{x_3}S^x_{x_4}\rangle\). For two interlaced pairs the modulus is still that of the product, and the sign is reversed.

Next we sum over all distances. Let
\begin{equation}\label{eq:L}
 L(n)=\frac14+\sum_{r=1}^nt(r),\qquad\Mb_N=\sum_{j\in\Z/N\Z}(-1)^j\,\Sb_j .
\end{equation}

\begin{main}[Staggered magnetization]\label{thm:moment}
The function \(L\) is slowly varying, that is \(L(\lfloor\lambda n\rfloor)/L(n)\to1\) for every \(\lambda>0\), and \(n\,t(n)/L(n)\to0\). As \(N\to\infty\) through even numbers and \(n\to\infty\),
\begin{equation}\label{eq:moment}
 \langle\Mb_N\cdot\Mb_N\rangle_N=(3+o(1))\,N\,L(N),\qquad\Bigl\langle\Bigl(\sum_{j=1}^n(-1)^j\Sb_j\Bigr)^2\Bigr\rangle=(3+o(1))\,n\,L(n).
\end{equation}
In particular both are of the form \(N^{1+o(1)}\) and \(n^{1+o(1)}\).
\end{main}

By Theorem~\ref{thm:two} each component contributes one third. We do not prove that \(L(n)\to\infty\). If \(L\) were bounded, the theorem would say that the moments are \((3L(\infty)+o(1))N\).

The last theorem on the chain concerns the energies of finite rings and the magnetization of a block. Let \(\cE_k(N)\) be the lowest eigenvalue of \(\cH_N\) on the states with \(\sum_jS^z_j=k\).

\begin{main}[Energies and block magnetization]\label{thm:energy}
\begin{enumerate}
\item[\textup{(a)}] For each fixed \(k\in\Z\), as \(N\to\infty\) through even numbers,
\begin{equation}\label{eq:energy}
 \cE_k(N)=N\Bigl(\frac14-\log2\Bigr)-\frac{\pi^2}{12N}+\frac{\pi^2k^2}{2N}+o\Bigl(\frac1N\Bigr).
\end{equation}
\item[\textup{(b)}] Let \(a\in\{x,y,z\}\) and \(\Sigma_n=\sum_{j=1}^nS^a_j\). As \(n\to\infty\),
\begin{equation}\label{eq:block}
 \langle\Sigma_n^2\rangle=\Bigl(\frac1{2\pi^2}+o(1)\Bigr)\log n,\qquad\langle\Sigma_{n'}^2\rangle-\langle\Sigma_n^2\rangle\to\frac1{2\pi^2}\log\lambda\ \text{ if }\ \frac{n'}n\to\lambda\in(0,\infty).
\end{equation}
\item[\textup{(c)}] For real \(g\in C^1_c(\R)\) the variable \(\sum_jg(j/R)S^a_j\) converges in law, as \(R\to\infty\), to a centred Gaussian variable. Its variance converges to \(\frac1{8\pi^2}\iint(g(x)-g(y))^2(x-y)^{-2}\,\dd x\,\dd y\).
\end{enumerate}
\end{main}

By (a), for fixed \(k\ge0\) and large \(N\) the energies \(\cE_k(N)<\cE_{k+1}(N)\) are different. A state of total spin \(S\) has a component with \(\sum_jS^z_j=m\) for every \(|m|\le S\). So \(\cE_k(N)\) is then also the lowest energy of a state of total spin \(k\). The proof of (a) uses only the Bethe ansatz and none of the preprints in Section~\ref{ssec:inputs}. The expansion \eqref{eq:energy} has been derived several times without proof, see Section~\ref{ssec:background}. For densities of flipped spins that converge fast enough to a limit in \((0,\frac12)\), Kozlowski proved such an expansion for the energies of the real particle-hole solutions of the Bethe equations \cite[Theorem~4.4]{Koz}, in particular for the lowest energy at this density. For the isotropic chain without a field we found no earlier proof.

\subsection{What is not claimed}\label{ssec:logs}

\paragraph{The logarithm.} Field theory predicts for each component
\begin{equation}\label{eq:log}
 (-1)^r\langle S^a_0S^a_r\rangle\sim\frac{(\log r)^{1/2}}{(2\pi)^{3/2}\,r}.
\end{equation}
The logarithm comes from an operator that is marginally irrelevant at the isotropic point. It was found by Giamarchi and Schulz \cite{GS}, by Singh, Fisher and Shankar \cite{SFS} and by Affleck, Gepner, Schulz and Ziman \cite{AGSZ}, see \cite{HHM} for these credits, and the amplitude by Affleck \cite[(26)]{Aff98}, see also \cite{Luk98,LT}. The theorems above allow \eqref{eq:log} and do not prove it. They show that \(r\,t(r)\) is slowly varying. They do not show that it converges, is bounded, or tends to infinity. With \eqref{eq:log} one would get \(\langle\Mb_N\cdot\Mb_N\rangle_N\sim4(2\pi)^{-3/2}N(\log N)^{3/2}\). We give no rates of convergence. In physics the next correction in \eqref{eq:energy} is smaller than \(1/N\) only by powers of \(\log N\) \cite{AGSZ,WE}, so one does not expect an error term with a smaller power of \(N\).

\paragraph{The exponent.} The exponent in \(t(r)=r^{-1+o(1)}\) is close to known results. By Theorem~\ref{thm:loops} below \(t(r)\) is one half of the probability that two edges at distance \(r\) lie on the same loop of the critical random-cluster model with \(q=4\). Chen, Duminil-Copin, He, Jacopin, Krachun, Manolescu and Xia \cite[Theorem~1.2]{CDH} proved that the two-arm probability of this model is \(N^{-1/2+o(1)}\). Two edges lie on one loop if and only if they are connected both in the random-cluster configuration and in the dual one. So a short argument with the separation of arms \cite[Theorem~8]{GMM} should give \(t(r)\) up to constants as the square of the two-arm probability, and hence the exponent. We do not use these results and did not find this argument in print. It gives the ratio in \eqref{eq:ratio} up to constants. The limit \(1/\lambda\) and all other statements above need more.

\subsection{The six-vertex model at \texorpdfstring{\(c=2\)}{c=2}}\label{ssec:sixv}

Let \(N,M\ge4\) be integers with \(N\) even, and let \(\TT_{N,M}=(\Z/N\Z)\times(\Z/M\Z)\) be the square grid on the torus. An \emph{arrow configuration} orients every edge so that each vertex has two incoming and two outgoing edges. A vertex has the weight \(2\) if its two horizontal arrows both point towards it or both point away from it, and the weight \(1\) otherwise. These are the weights \(a=b=1\), \(c=2\), and \(\Delta=(a^2+b^2-c^2)/(2ab)=-1\). The partition function \(Z_{N,M}\) is the sum over the arrow configurations of the products of the vertex weights. The ground state of \eqref{eq:Ham} is, up to signs, the leading eigenvector of the row transfer matrix of this model (Section~\ref{sec:ring}).

In \cite{PeiT} we studied the model with \(\sqrt3\le c<2\), that is \(-1<\Delta\le-\frac12\), on the torus, and in \cite{PeiS} its split edges. The theorems below are the case \(c=2\) of the main theorems there. In the notation of these papers \(\theta=\arccos\Delta=\pi\), \(\alpha=\theta/\pi=1\) and \(K=\pi/(2\theta)=\frac12\).

\paragraph{Split edges.} A \emph{split edge}, or \emph{defect}, is an edge whose two halves carry opposite arrows. It is a \emph{source}, with charge \(\sigma=1\), if both halves point away from the midpoint, and a \emph{sink}, with charge \(\sigma=-1\), if both point towards it. The split edge itself has weight one, and at a vertex the ice rule and the weights refer to the half edges at this vertex. For a finite set \(S\) of edges with charges and a function \(Y\) of the arrows at finitely many other edges let \(\zeta_{N,M}(S;Y)\) be the sum of the weights times \(Y\) over the configurations in which exactly the edges of \(S\) are split, with the given charges, divided by \(Z_{N,M}\). We write \(\zeta_{N,M}(S)=\zeta_{N,M}(S;1)\). This is zero unless \(S\) is \emph{neutral}, that is \(\sum\sigma_i=0\). The position of a split edge is its midpoint.

Let \(T\) be the row-to-row transfer matrix on rows of \(N\) vertical arrows, \(T_k\) its block on the rows with \(N/2-k\) up arrows, \(\Lambda_k\) the largest eigenvalue of \(T_k\) and \(v_k\) its positive unit eigenvector. On a torus we measure defects in units of
\begin{equation}\label{eq:FN}
 F_N=\langle v_{-1},S^+_0v_0\rangle>0,
\end{equation}
where \(S^+_0\) turns a down arrow in the column \(0\) into an up arrow. Let \(\vartheta_1\) be the theta function, \(\vartheta_1(v|\ii\tau)=2\sum_{n\ge0}(-1)^n\ee^{-\pi\tau(n+1/2)^2}\sin((2n+1)\pi v)\). For distinct points \(w_i=(u_i,y_i)\) of \(\TT_\tau=\R^2/(\Z\times\tau\Z)\) and \(\sum\sigma_i=0\) let \(\mathsf U=\sum\sigma_iu_i\), \(\mathsf Y=\sum\sigma_iy_i\) and
\begin{equation}\label{eq:E}
 \cG_\tau(w,\sigma)=\prod_{i<j}\left|\frac{2\pi\,\vartheta_1(u_i-u_j+\ii(y_i-y_j)|\ii\tau)}{\vartheta_1'(0|\ii\tau)}\right|^{\sigma_i\sigma_j}\,\frac{\sum_{k\in\Z}\ee^{-\pi(\tau k^2+2k\mathsf Y)}}{\sum_{k\in\Z}\ee^{-\pi\tau k^2}}\,\frac{\sum_{j\in\Z}\ee^{-\pi\tau j^2}\cos2\pi j\mathsf U}{\sum_{j\in\Z}\ee^{-\pi\tau j^2}} .
\end{equation}

\begin{main}[Split edges]\label{thm:split}
\begin{enumerate}
\item[\textup{(a)}] Let \(N,M\) be even, \(N,M\to\infty\) and \(M/N\to\tau\in(0,\infty)\). Let \(S\) consist of \(p\) split edges, horizontal or vertical, with fixed charges and \(\sum\sigma_i=0\), whose midpoints divided by \(N\) converge to distinct points \(w_i\) of \(\TT_\tau\). Then \(F_N^{-p}\,\zeta_{N,M}(S)\to\cG_\tau(w,\sigma)\), and \(F_M^2/F_N^2\to1/\tau\).
\item[\textup{(b)}] For every finite set \(S\) of split edges of \(\Z^2\) and every function \(Y\) of finitely many other arrows \(\zeta_{N,M}(S;Y)\) converges to a limit \(\zpl(S;Y)\) as \(N,M\to\infty\) through even numbers in any way.
\item[\textup{(c)}] Let \(\beta(r)=\zpl(S)\) for a source and a sink on two vertical edges in one row at distance \(r\). Then \(\beta(r)>0\), \(\beta(\lfloor\lambda r\rfloor)/\beta(r)\to1/\lambda\) uniformly for \(\lambda\) in compact subsets of \((0,\infty)\), and \(\beta(r)/F_N^2\to1/(2\pi\rho)\) if \(r/N\to\rho\in(0,\infty)\).
\item[\textup{(d)}] Let \(z_1,\dots,z_p\) be distinct points of \(\R^2\) and \(\sum\sigma_i=0\). Let \(S_R\) consist of \(p\) split edges, horizontal or vertical, with charges \(\sigma_i\) and midpoints \(Rz_i+o(R)\). Then \(\beta(R)^{-p/2}\,\zpl(S_R)\to\prod_{i<j}|z_i-z_j|^{\sigma_i\sigma_j}\) as \(R\to\infty\) through the integers.
\end{enumerate}
\end{main}

We write \(\zpl(S)=\zpl(S;1)\). By (d) the correlation of a source and a sink at Euclidean distance \(r(1+o(1))\) is \(\beta(r)(1+o(1))\) in every direction and for all types of edges. Theorem~\ref{thm:flips} is the case of vertical edges in one row, and \(t(r)=\beta(r)\).

\paragraph{The height on the torus.} The face to the left of an arrow is one unit higher than the face to its right. This defines a height \(h\) on the faces of the covering grid up to a constant. We fix one face and require its height to be even. For even \(N,M\) the height has two periods, \(h(\cdot+(N,0))-h=2k\) and \(h(\cdot+(0,M))-h=2m\), where \(\frac N2-k\) is the number of up arrows in a row. Let \(Z_{km}(N,M)\) be the part of \(Z_{N,M}\) with these periods. We rescale \(\TT_{N,M}\) to \(\TT_\tau\) by \((x_1,x_2)\mapsto(x_1/N,\tau x_2/M)\), extend \(h\) as a function that is constant on faces, and put
\begin{equation}\label{eq:VX}
 V(x)=h(x)-2kx_1-2mx_2/\tau,\qquad\langle V\rangle=\frac1\tau\int_{\TT_\tau}V,\qquad X=V-\langle V\rangle .
\end{equation}
Let \(\eta(\ii\tau)=\ee^{-\pi\tau/12}\prod_{n\ge1}(1-\ee^{-2\pi n\tau})\), and let
\begin{equation}\label{eq:f0}
 f_0=\int_\R\frac{\log(1+x^{-2})}{4\cosh\pi x}\,\dd x=2\log\frac{\Gamma(\frac14)}{2\,\Gamma(\frac34)}=0.78318\ldots
\end{equation}

\begin{main}[The torus]\label{thm:torus}
Let \(N\) be even.
\begin{enumerate}
\item[\textup{(a)}] If \(N,M\to\infty\), \(M/N\to\tau\in(0,\infty)\) and \((-1)^M=\varepsilon\) is constant, then
\begin{equation}\label{eq:Z}
 \ee^{-f_0NM}Z_{N,M}\longrightarrow\frac1{\eta(\ii\tau)^2}\sum_{j\in\Z}\varepsilon^j\ee^{-\pi\tau j^2}\sum_{k\in\Z}\ee^{-\pi\tau k^2}.
\end{equation}
For even \(M\) also \(\ee^{-f_0NM}Z_{km}(N,M)\to\tau^{-1/2}\,\eta(\ii\tau)^{-2}\,\ee^{-\pi(\tau k^2+m^2/\tau)}\) in \(\ell^1(\Z^2)\).
\item[\textup{(b)}] Let \(M\) be even and \(M/N\to\tau\). Then \((k,m)\), \(X\) and \(\langle V\rangle\) modulo two converge jointly in law, in \(\Z^2\times H^{-s}(\TT_\tau)\times\R/2\Z\) for every \(s>0\), to three independent variables. The first has probabilities proportional to \(\exp[-\pi(\tau k^2+m^2/\tau)]\). The second is the free field \(\Phi\) with \(\langle\Phi,1\rangle=0\) and \(\EE\langle\Phi,g\rangle^2=\frac2\pi\int g(-\Delta)^{-1}g\) for smooth \(g\) with \(\int g=0\). The third is uniform.
\item[\textup{(c)}] Fix \(k\). As \(N\to\infty\), \(\log\Lambda_k=Nf_0+(\frac\pi6-\pi k^2)/N+o(1/N)\). The numbers \(-N\log(|\lambda|/\Lambda_k)\), over the eigenvalues \(\lambda\ne0\) of \(T_k\) with multiplicity, converge with multiplicity in every bounded interval to the list
\begin{equation}\label{eq:list}
 E_{j,\mathbf n}=\pi j^2+2\pi\sum_{r\ge1}r\,(n^+_r+n^-_r),\qquad j\in\Z,\quad n^\pm_r\in\Z_{\ge0}\text{ with finitely many nonzero}.
\end{equation}
The eigenvectors that belong to one value \(E\) of the list span a space on which \(\sgn T_k\) and the translation by one site have the joint eigenvalues \(\bigl((-1)^j,(-1)^j\ee^{2\pi\ii(jk+\ell)/N}\bigr)\), \(\ell=\sum r(n^+_r-n^-_r)\), over the labels with \(E_{j,\mathbf n}=E\).
\end{enumerate}
\end{main}

At \(\theta=\pi\) the labels \((j,\mathbf n)\) in \eqref{eq:list} have more coincidences than for \(\theta<\pi\), for example \(E=4\pi\) for \(j=\pm2\) without oscillators and for \(j=0\) with \(\sum r(n_r^++n_r^-)=2\). Equal energies force \(j^2-j'^2\in2\Z\), so the sign \((-1)^j\) is still a function of \(E\). For even \(M\) and \(\varepsilon=1\) the limit in \eqref{eq:Z} is the partition function of the \(\mathrm{SU}(2)\) theory at level one, as conformal field theory predicts.

\paragraph{Staggered arrows and loops.} We colour the faces black and white like a chessboard. The \emph{reference direction} of an edge is the one with the black face on its left. Let \(\hs_e=1\) if the arrow at \(e\) agrees with it and \(\hs_e=-1\) otherwise. For the vertical edges of one row this is the arrow times an alternating sign. The black faces and the vertices of \(\Z^2\) are the vertices and the edges of another square lattice \(\mathbb L\), in which a vertex of \(\Z^2\) joins the two black faces that meet there. Its medial edges are the edges of \(\Z^2\). Let \(\phi\) be the critical random-cluster measure on \(\mathbb L\) with \(q=4\), that is \(p=\frac23\). The interfaces between clusters and dual clusters are loops that run along the edges of \(\Z^2\) and turn at every vertex.

\begin{main}[Staggered arrows and loops]\label{thm:loops}
\begin{enumerate}
\item[\textup{(a)}] For distinct edges \(e_1,\dots,e_p\), on \(\TT_{N,M}\) with even \(N,M\) and in the plane,
\begin{equation}\label{eq:stag}
 \EE\prod_{i=1}^p\hs_{e_i}=\sum_{\sigma\in\{\pm1\}^p}\zeta(\{(e_i,\sigma_i)\}_{i\le p}).
\end{equation}
So if \(e_i\) is at \(Rz_i+o(R)\) with distinct \(z_i\in\R^2\), then
\begin{equation*}
 \beta(R)^{-p/2}\,\Epl\prod_{i=1}^p\hs_{e_i}\longrightarrow\sum_{\sigma:\,\sum\sigma_i=0}\ \prod_{i<j}|z_i-z_j|^{\sigma_i\sigma_j}.
\end{equation*}
\item[\textup{(b)}] For any two edges \(e\ne f\) of \(\Z^2\) the probability \(\phi(e\text{ and }f\text{ lie on one loop})\) is \(2\,\zpl(S)\) for a source at \(e\) and a sink at \(f\). If their distance is \(r(1+o(1))\), it is \(2\beta(r)(1+o(1))\) in every direction, and the ratio of its values at the distances \(\lambda r\) and \(r\) tends to \(1/\lambda\).
\end{enumerate}
\end{main}

For two edges the right side of \eqref{eq:stag} is \(2\zeta(S)\). The correlation \(\Epl\hs_e\hs_f\) therefore decays like \(r^{-1+o(1)}\). This does not contradict the Gaussian limit of the height, whose gradient has correlations of order \(r^{-2}\). The product \(\hs_e\hs_f\) alternates in sign with respect to the product of the arrows, and it disappears in smooth averages.

\subsection{Background}\label{ssec:background}

\paragraph{Loops and power bounds.} Aizenman and Nachtergaele \cite[(2.9)]{AN} wrote spin correlations of quantum chains as probabilities that two points of space-time lie on one loop, and showed for a class of chains that either the translation symmetry is broken or the correlations decay slowly, in the sense that \(\sum_r|r\langle S^z_0S^z_r\rangle|=\infty\) \cite[Theorem~6.1]{AN}. See also Affleck and Lieb \cite{AL} for an earlier dichotomy and Ueltschi \cite{Uel} for further loop representations. For spin \(\frac12\) the loops belong to a random-cluster model with \(q=4\) in continuous time. Duminil-Copin, Li and Manolescu \cite[Theorem~1.5]{DLM} proved that this model is critical, with upper and lower power bounds for its connection probabilities. Ryan \cite[Theorem~1.1]{Ryan} stated the consequence for the chain, \(C_1r^{-\alpha_1}\le(-1)^r\langle S^x_0S^x_r\rangle\le C_2r^{-\alpha_2}\) with exponents that are not identified. He proved such bounds and the convergence to the limit state for the XXZ chain, in which \(S^z_jS^z_{j+1}\) has a coefficient \(\Delta'\), for all \(\Delta'\in[-\frac12,1]\). He also expressed the correlation of two spins by connection probabilities in the Lorentz mirror model \cite[Lemma~3.4]{Ryan}. Theorem~\ref{thm:loops}(b) for two edges in one row is a statement of the same kind for the loops of the critical random-cluster model.

\paragraph{Predictions.} The law \(1/r\) goes back to Luther and Peschel \cite{LP}, and the logarithm is discussed in Section~\ref{ssec:logs}. Products as in Theorem~\ref{thm:flips} were derived for the XXZ chain in the critical regime from the Bethe ansatz, under assumptions and without the logarithm \cite{KKMT,KM}. The interpretation of split edges as magnetic charges, and the conjecture that the height on the torus converges to a compactified free field for \(0<c<2\), are due to Dub\'edat \cite[pp.~21--22]{Dub}. Together they suggest the limit in Theorem~\ref{thm:split}(a), which concerns the endpoint of his range. The limits in Theorem~\ref{thm:directions} belong to the \(\mathrm{SU}(2)\) Wess--Zumino--Witten model at level one \cite{Aff86,AH,KZ}. Correlations of two distant pairs of spins were compared with this theory numerically in \cite{PTKS}. The second moment is predicted to grow like \(N(\log N)^{3/2}\) for the ring \cite{HHM}. The corresponding singularity of the structure factor of the infinite chain is in \cite[(27)]{Aff98}, and the one at positive temperature in \cite{SSS}. The formula \eqref{eq:energy} was derived with the method of de Vega and Woynarovich \cite{dVW}, for the isotropic chain by Avdeev and D\"orfel \cite{AD}, see also \cite{Ham,WE,AGSZ}. The term \(-\pi^2/(12N)\) is the universal one of \cite{Aff,BCN} with central charge one and velocity \(\frac\pi2\). The constant \(1/(2\pi^2)\) in \eqref{eq:block} is predicted in \cite[(14)]{SRL} in the form \(K/\pi^2\). By the text after (14) the value at the isotropic point is \(K=\frac12\) there. See also \cite{SRF}. For the six-vertex model with \(1\le c\le2\) the logarithmic order of the variance of the height was proved in \cite[Theorem~1.1]{DKMO}. The exponent one for two points on a loop at \(q=4\) agrees with the Coulomb gas \cite{Nie}.

\paragraph{Limits at \(q=4\) and \(c=2\).} The Gaussian limit of the height at \(c=2\) in the plane is a theorem of Duminil-Copin, Kozlowski, Lammers and Manolescu \cite{DKLM}, and the limit in domains one of Averous, Duminil-Copin, He, Lammers and Manolescu \cite{ADHLM}. For critical exponents at \(q=4\) see \cite{CDH}, and for connectivities of three and four points \cite{CXZ}. We did not find in these papers statements on split edges, on the decay of spin correlations or on the probability that two edges lie on one loop. For \(-1<\Delta\le-\frac12\) the split edges and the transverse correlations of the XXZ chain are treated in \cite{PeiS}, and electric and magnetic charges together in \cite{PeiJ}. Electric fields at \(\Delta=-1\), correlations at different times and odd rings are not treated here.

We found no earlier proof of Theorems~\ref{thm:two} to~\ref{thm:loops}, except for the parts that are attributed above.

\subsection{Inputs}\label{ssec:inputs}

We state the theorems without conditions. Their proofs use the following recent papers, which have not been refereed.
\begin{enumerate}
\item[(1)] Our papers \cite{PeiT} on the torus and \cite{PeiS} on split edges. We use the proofs there, with the changes that are described in Sections~\ref{sec:torus} and~\ref{sec:split}.
\item[(2)] \cite{DKLM} (arXiv:2603.06268). We use the level lines and the plane law at \(c=2\), and Theorems~6.1 and~7.1 on limits along sequences, with the statements that enter their proofs (see the proof of Lemma~\ref{lem:gauss}). For Theorem~4.5, Corollaries~4.6 and~4.7 and Theorem~4.8 of \cite{DKLM} at \(c=2\) we have a second proof with the same plan, which uses the loops of the random-cluster model with \(q=4\) in place of level lines \cite{PeiRM}. The part of this that concerns Corollary~4.6 is also contained in \cite[Section~16.1, (16.8) and (16.9)]{OAI223}. We do not use Theorems~4.3 and~4.4 of \cite{DKLM} on the value of the variance.
\item[(3)] \cite{ADHLM} (arXiv:2610.07454). We use the approximate independence of distant regions and the approximate harmonicity of the height, in the form of \cite[Appendices~B and~C]{PeiT}.
\item[(4)] The \mbox{OpenAI} manuscript \cite{OAI223}. We use Theorem~16.1, the invariance of the correlations of the height under all isometries of the plane in the limit at \(q=4\). It rests on the rotation invariance of critical random-cluster models of Duminil-Copin, Kozlowski, Krachun, Manolescu and Oulamara \cite{DKKMO} (arXiv:2012.11672), namely Theorem~1.9 and Propositions~3.7 and~3.12 there. For fixed angles our note \cite{PeiFA} contains complete proofs of the steps that are printed in outline in \cite{DKKMO}. The description of the plane law of the arrows by the loops, which is also needed there, is Lemma~\ref{lem:fk}.
\end{enumerate}
We checked the proofs of these statements with AI assistance. No human referee has checked them, the papers of the author, or this paper. The published results that we use most are the box-crossing estimates of \cite{DST} at \(q=4\) and those of \cite{DKMO} for level lines. The \mbox{OpenAI} manuscripts on the Gaussian limit of the six-vertex model and on random-cluster interfaces for \(1\le q<4\) are not used in this paper.

Theorem~\ref{thm:energy}(a) uses none of the papers in this list. It rests on Sections~\ref{ssec:family} and~\ref{sec:bethe} and Appendix~\ref{app:bethe}, where the proof is given in full, except for the classical coordinate Bethe ansatz, which we take from \cite[Section~1.3]{DKKMT}.

\subsection{Outline}\label{ssec:outline}

Section~\ref{sec:ring} connects the ring with the row transfer matrix of the six-vertex model at \(c=2\). The two commute, the ground state is a singlet, and products of spin flips are correlations of split edges on infinitely long tori. Section~\ref{sec:bethe} contains the largest eigenvalues of the transfer matrix in each sector and the energies of the ring, by the Bethe ansatz with rational equations. Section~\ref{sec:loops} describes the arrows at \(c=2\) as fair orientations of the loops of the random-cluster model with \(q=4\), and replaces the only lemma of \cite{PeiS} that needs \(c<2\). In Section~\ref{sec:torus} we prove the Gaussian limit with moments, determine the variance from the torus and the eigenvalues, and obtain Theorem~\ref{thm:torus}. Section~\ref{sec:split} contains Theorem~\ref{thm:split} and an extension to additional local functions. Section~\ref{sec:chain} transfers the results to the infinite chain and proves Theorems~\ref{thm:two}, \ref{thm:flips} and~\ref{thm:energy}(b), (c). Section~\ref{sec:directions} uses the rotation invariance and proves Theorem~\ref{thm:directions}. Section~\ref{sec:moments} compares the ring with the infinite chain at all distances and proves Theorem~\ref{thm:moment}. Section~\ref{sec:stag} contains the proof of Theorem~\ref{thm:loops}, and Appendix~\ref{app:bethe} the Bethe equations at fixed \(N\).

\section{The ring and the row transfer matrix}\label{sec:ring}

\subsection{Conventions}\label{ssec:conv}

We use the conventions of \cite{PeiT,PeiS}. An up arrow on a vertical edge is \(S^z=\frac12\). A row of \(N\) vertical arrows is a vector of the standard basis of \((\C^2)^{\otimes N}\). The row-to-row transfer matrix \(T\) maps the arrows below a row of vertices to the arrows above it. Its entry is the sum over the horizontal arrows of the products of the \(N\) vertex weights. It is real, symmetric and has nonnegative entries. It preserves the number of up arrows. The block \(T_k\) belongs to the rows with \(\frac N2-k\) up arrows, that is \(\sum_jS^z_j=-k\). All weights are positive, the diagonal entries of \(T_k\) are positive, and neighbouring arrows can be exchanged. So \(T_k\) is primitive, and \(\Lambda_k\) is a simple eigenvalue. Reversal of all arrows gives \(\Lambda_k=\Lambda_{-k}\), and it maps \(v_k\) to \(v_{-k}\).

We write \(\PP_{N,M}\) for the law of the arrows on \(\TT_{N,M}\). Then \(Z_{N,M}=\Tr T^M\). The operators \(S^\pm_x\) and functions of the \(S^z_x\) act on a row, and a vertical split edge in the column \(x\) with charge \(\pm1\) is the operator \(S^\pm_x\) between two rows. The Hilbert--Schmidt norm is \(\|\cdot\|_\HS\). The letters \(C,a,b,\kappa\) stand for positive constants that may change from line to line. They do not depend on \(N\) and \(M\).

\subsection{A commuting family}\label{ssec:family}

Let \(\GG=\prod_{j\text{ odd}}2S^z_j\). This is a diagonal matrix with entries \(\pm1\), \(\GG S^\pm_x\GG=(-1)^xS^\pm_x\) and \(\GG S^z_x\GG=S^z_x\). As \(N\) is even,
\begin{equation}\label{eq:Htilde}
 \widetilde\cH_N:=\GG\cH_N\GG=-\sum_j\bigl(S^x_jS^x_{j+1}+S^y_jS^y_{j+1}-S^z_jS^z_{j+1}\bigr).
\end{equation}
For \(c<2\) the transfer matrix and the XXZ Hamiltonian are connected by a family of weights with trigonometric functions. It degenerates at \(c=2\). We use its rational limit. For \(|x|\le1\) let \(T(x)\) be the row matrix with the vertex weights
\begin{equation}\label{eq:family}
 a=1+x,\qquad b=1-x,\qquad c=2 .
\end{equation}
Here \(a\) belongs to the vertices at which the horizontal and the vertical arrows go straight through in the same sense, that is right and up, or left and down. The weight \(b\) belongs to those at which they go straight through in opposite senses. So \(T(0)=T\), and \((a^2+b^2-c^2)/(2ab)=-1\) for \(|x|<1\).

\begin{lemma}\label{lem:family}
Let \(N\) be even.
\begin{enumerate}
\item[(a)] The matrices \(T(x)\), \(|x|\le1\), commute. On the block with \(n\) up arrows \(T(x)=(-1)^n\,\GG T'(x)\GG\), where the matrices \(T'(x)\) commute with \(g^{\otimes N}\) for all \(g\in\mathrm{SU}(2)\).
\item[(b)] \(T(1)=2^N\mathsf U\), where \(\mathsf U\) is a translation by one site, and \(T(1)^{-1}\frac{\dd T}{\dd x}(1)=\widetilde\cH_N+\frac N4\).
\item[(c)] \(\widetilde\cH_N\) commutes with \(T\). The vector \(v_k\) is an eigenvector of \(\widetilde\cH_N\) and of \(\mathsf U\), with \(\mathsf Uv_k=v_k\). Its eigenvalue for \(\widetilde\cH_N\) is \(\cE_k(N)\), the lowest one on \(\sum_jS^z_j=-k\), and this eigenvalue is simple.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(T'(x)\) be the row matrix with \(b\) replaced by \(-b=x-1\). In terms of an auxiliary spin \(0\), where up means an arrow to the right, the vertex at the site \(j\) is then the operator \(R_{0j}(x)=(x-1)+2\mathsf P_{0j}\), and \(\mathsf P_{0j}\) exchanges two spins. Indeed on two equal spins it is \(x-1+2=a\), and on two different spins its diagonal part is \(-b\) and its off-diagonal part is \(2=c\). This is Yang's solution of the Yang--Baxter equation. So the matrices \(T'(x)=\Tr_0\prod_jR_{0j}(x)\) commute, first if the intertwiner \((x-x')+2\mathsf P\) is invertible, and then for all \(x,x'\), because they are polynomials. As \(\mathsf P\) commutes with \(g\otimes g\), the matrix \(T'(x)\) commutes with \(g^{\otimes N}\).

Let \(h_j\in\{0,1\}\) be the auxiliary spin before the site \(j\), and \(\xi_j,\xi_j'\in\{0,1\}\) the vertical spins below and above, where \(1\) stands for up. By the ice rule \(h_{j+1}+\xi_j'=h_j+\xi_j\). We have \(h_{j+1}=\xi_j\) at the vertices of type \(a\) and \(c\), and \(h_{j+1}\ne\xi_j\) at those of type \(b\). So the number \(n_b\) of vertices of type \(b\) in the row satisfies \(n_b\equiv\sum_j(h_j+\xi_j)\) modulo \(2\). As \(N\) is even,
\begin{equation*}
 \sum_jh_j=\sum_{j\text{ odd}}(h_j+h_{j+1})\equiv\sum_{j\text{ odd}}(\xi_j+\xi'_j).
\end{equation*}
Hence \((-1)^{n_b}=(-1)^{\sum_j\xi_j}\,(-1)^{\sum_{j\text{ odd}}\xi_j}\,(-1)^{\sum_{j\text{ odd}}\xi_j'}\). The entry of \(\GG\) at \(\xi\) is \((-1)^{\sum_{j\text{ odd}}\xi_j}\) up to a constant sign. This is the formula for \(T(x)\). So the \(T(x)\) commute.

(b) At \(x=1\) we have \(R_{0j}=2\mathsf P_{0j}\), so \(T'(1)=2^N\mathsf U\) with a translation \(\mathsf U\) by one site. In the derivative one factor is replaced by the identity. So \(2^{-N}\mathsf U^{-1}\frac{\dd T'}{\dd x}(1)=\frac12\sum_j\mathsf P_{j,j+1}=\frac12\sum_j(2\Sb_j\cdot\Sb_{j+1}+\frac12)=\cH_N+\frac N4\). We conjugate with \(\GG\). On a block \(\GG\mathsf U\GG=\pm\mathsf U\), and \(T(1)\) has nonnegative entries, so \(T(1)=2^N\mathsf U\).

(c) For \(|x|<1\) the weights are positive, so \(T(x)\) is primitive on each block, like \(T\). As \(T(x)\) commutes with \(T\), it maps \(v_k\) to a multiple of \(v_k\). So \(T(x)v_k=\lambda(x)v_k\) with a polynomial \(\lambda\), for all \(|x|\le1\) by continuity. At \(x=1\) this says that \(\mathsf Uv_k\) is a multiple of \(v_k\). As \(v_k>0\) and \(\mathsf U\) permutes the coordinates, \(\mathsf Uv_k=v_k\). By (b) \(v_k\) is an eigenvector of \(\widetilde\cH_N\). The off-diagonal entries of \(\widetilde\cH_N\) are \(-\frac12\) or \(0\), and \(\widetilde\cH_N\) is irreducible on the block. So its lowest eigenvalue there is simple, and it is the only one with a positive eigenvector. As \(T=T(0)\) commutes with \(T(1)\) and with \(\frac{\dd T}{\dd x}(1)\), it commutes with \(\widetilde\cH_N\).
\end{proof}

\subsection{The ground state}\label{ssec:singlet}

The following lemma is Marshall's theorem \cite{Marshall,LM} for the ring. We include the short proof, because it also gives the comparison of \(\Lambda_k\) and \(\Lambda_0\).

\begin{lemma}\label{lem:singlet}
Let \(N\) be even. The ground state of \(\cH_N\) is unique, it is \(\GG v_0\), and it has total spin \(0\). So \(\langle\cdot\rangle_N\) is invariant under \(g^{\otimes N}\) for all \(g\in\mathrm{SU}(2)\), under translations, and under time reversal. Moreover \(\Lambda_k<\Lambda_0\) for all \(k\ne0\).
\end{lemma}

\begin{proof}
Every multiplet of the total spin contains a vector with \(\sum_jS^z_j=0\). So the lowest eigenvalue of \(\cH_N\) is the one on this block. By Lemma~\ref{lem:family}(c) it is simple there, with the eigenvector \(\GG v_0\).

Let \(\psi\) be the product of the singlets \((|{\uparrow\downarrow}\rangle-|{\downarrow\uparrow}\rangle)/\sqrt2\) on the pairs of sites \(2i,2i+1\) with \(0\le i<\frac N2\). In a coordinate with one up spin in each pair, \(\GG\) contributes the factor \(-1\) for every pair in the state \({\uparrow\downarrow}\), and \(\psi\) contributes \(-1\) for every pair in the state \({\downarrow\uparrow}\). So all nonzero coordinates of \(\GG\psi\) have the sign \((-1)^{N/2}\), and \(\langle\psi,\GG v_0\rangle=\langle\GG\psi,v_0\rangle\ne0\). The square of the total spin commutes with \(\cH_N\). So \(\GG v_0\) has a definite total spin, and it is \(0\) because \(\psi\) has spin \(0\). Every multiplet in the eigenspace of the lowest eigenvalue has exactly one vector, up to a factor, in the block \(\sum_jS^z_j=0\). As the eigenvalue is simple there, the eigenspace is one multiplet, and it has spin \(0\). So the eigenvalue is simple in the whole space. The vector \(\GG v_0\) is therefore fixed by all \(g^{\otimes N}\). It is fixed by translations up to a sign, by Lemma~\ref{lem:family}(c), and by time reversal up to a phase, because the eigenvalue is simple.

Let \(k\ne0\) and \(n=\frac N2-k\). By Lemma~\ref{lem:family}(a) the vector \(\GG v_k\) is an eigenvector of \(T'(0)\) with the eigenvalue \((-1)^n\Lambda_k\). As \(T'(0)\) commutes with the total spin, some component of \(\GG v_k\) with a definite spin \(s\) is a nonzero eigenvector for the same eigenvalue, and \(s\ge|k|\). We apply \(|k|\) times \(\sum_jS^+_j\) or \(\sum_jS^-_j\) to it, and obtain a nonzero eigenvector \(\chi\) of \(T'(0)\) with \(\sum_jS^z_j=0\). It is orthogonal to \(\GG v_0\), because \(s>0\). So \(\GG\chi\) is an eigenvector of \(T_0\) with the eigenvalue \((-1)^{N/2+n}\Lambda_k\), and it is orthogonal to \(v_0\). As \(T_0\) is primitive, \(\Lambda_k<\Lambda_0\).
\end{proof}

\begin{lemma}[Spin flips are split edges]\label{lem:flips}
Let \(N\) be even, \(x_1,\dots,x_p\) distinct sites, \(\sigma_i\in\{+,-\}\), and let \(Y\) be a function of the \(S^z_x\) at other sites. Let \(S\) consist of split edges with the charges \(\sigma_i\) on the vertical edges in the columns \(x_i\) of one row, and let \(Y\) also denote the same function of the arrows in this row. Then
\begin{equation}\label{eq:flipsplit}
 \prod_{i=1}^p(-1)^{x_i}\Bigl\langle\prod_{i=1}^pS^{\sigma_i}_{x_i}\,Y\Bigr\rangle_N=\lim_{M\to\infty,\ M\text{ even}}\zeta_{N,M}(S;Y).
\end{equation}
\end{lemma}

\begin{proof}
Let \(\cO=\prod_iS^{\sigma_i}_{x_i}Y\). Then \(\zeta_{N,M}(S;Y)=\Tr(T^M\cO)/\Tr T^M\). By Lemma~\ref{lem:singlet} and the primitivity of the blocks, \(\Lambda_0\) is a simple eigenvalue of \(T\), and all others are smaller in absolute value. So the limit is \(\langle v_0,\cO v_0\rangle\). The conjugation with \(\GG\) changes only the signs of the \(S^\pm_x\), and it gives the factor \(\prod_i(-1)^{x_i}\).
\end{proof}

\section{The largest eigenvalues and the energies of rings}\label{sec:bethe}

In this section we prove the following expansion and Theorem~\ref{thm:energy}(a).

\begin{proposition}\label{prop:perron}
For each fixed \(k\in\Z\), as \(N\to\infty\) through even numbers, with \(f_0\) from \eqref{eq:f0},
\begin{equation}\label{eq:perron}
 \log\Lambda_k(N)=Nf_0+\frac{\pi/6-\pi k^2}N+o\Bigl(\frac1N\Bigr).
\end{equation}
\end{proposition}

The method is the classical comparison of the counting function of the Bethe roots with the counting staircase \cite{dVW,DdV}. The proof for \(-1<\Delta\le-\frac12\) in \cite[Section~7]{PeiT} does not apply at \(\Delta=-1\), because the kernel of the resolvent now has integral \(\frac12\) and no exponential decay. We use the real Bethe roots at each fixed \(N\), take the limit \(\Delta\to-1\), and do the asymptotic analysis directly at \(\Delta=-1\). The statements on these roots that we need are proved in Appendix~\ref{app:bethe}. The section and the appendix use none of the papers in Section~\ref{ssec:inputs}. Constants may depend on \(k\). Reversal of all arrows shows that it suffices to take \(k\ge0\). We put \(n=\frac N2-k\ge1\), and \(\delta=1\) if \(n\) is odd, \(\delta=0\) if \(n\) is even.

\subsection{The rational Bethe roots}\label{ssec:roots}

Let \(p(x)=2\arctan2x\) and \(v(x)=2\arctan x\).

\begin{lemma}\label{lem:roots}
There are real numbers \(u_1<\dots<u_n\) with \(u_{n+1-j}=-u_j\) such that the function
\begin{equation}\label{eq:F}
 F(x)=\frac1{2\pi}\Bigl(Np(x)-\sum_{j=1}^nv(x-u_j)\Bigr)
\end{equation}
satisfies \(F(u_j)=j-\frac{n+1}2\) for \(1\le j\le n\), and with \(D=F'(0)\), \(f(x)=\frac12\log(1+x^{-2})\)
\begin{equation}\label{eq:logL}
 \log\Lambda_k=\log2+\delta\log(\pi D)+\sum_{u_j\ne0}f(u_j),\qquad D>0\ \text{ if }\delta=1 .
\end{equation}
Moreover
\begin{equation}\label{eq:Eroots}
 \cE_k(N)=\frac N4-\sum_{j=1}^n\frac2{4u_j^2+1}.
\end{equation}
\end{lemma}

\begin{proof}
For \(0<\zeta\le\frac\pi2\) let \(u_1<\dots<u_n\) be the real numbers of Lemma~\ref{lem:BAE}, which belong to the model with \(\Delta=-\cos\zeta\). This list is symmetric, and \(F_\zeta(u_j)=j-\frac{n+1}2\) for
\begin{equation}\label{eq:Fzeta}
 F_\zeta(x)=\frac1{2\pi}\Bigl(Np_\zeta(x)-\sum_jv_\zeta(x-u_j)\Bigr),\qquad\begin{aligned}p_\zeta(x)&=2\arctan(\tanh(\zeta x)\cot\tfrac\zeta2),\\v_\zeta(x)&=2\arctan(\tanh(\zeta x)\cot\zeta).\end{aligned}
\end{equation}
As \(\zeta\to0\) at fixed \(N\) and \(n\), \(p_\zeta\to p\) and \(v_\zeta\to v\) in \(C^1\) on compact sets. As \(\zeta\cot\frac\zeta2\le2\) and \(\zeta\cot\zeta\le1\), the first derivatives are bounded on \(\R\), uniformly in \(\zeta\). Since \(F_\zeta(u_{j+1})-F_\zeta(u_j)=1\), the distances of the \(u_j\) are bounded below.

Take a sequence \(\zeta\to0\) along which all \(u_j\) have limits in \([-\infty,\infty]\). We show that they are finite. If \(x_\zeta\to+\infty\), then \(\tanh(\zeta x_\zeta)/\zeta\to\infty\), so \(p_\zeta(x_\zeta)\) and \(v_\zeta(x_\zeta)\) tend to \(\pi\). Suppose that exactly the \(m\ge1\) largest \(u_j\) tend to \(+\infty\). We add the equations for these \(j\). The terms \(v_\zeta(u_i-u_j)\) with both indices in this group cancel, because \(v_\zeta\) is odd, and all other phases tend to \(\pi\). So
\begin{equation*}
 \frac m2(N-n+m)=\sum_{j=n-m+1}^n\Bigl(j-\frac{n+1}2\Bigr)=\frac{m(n-m)}2 .
\end{equation*}
This says \(N=2(n-m)\), which is impossible because \(2n\le N\). By symmetry no \(u_j\) tends to \(-\infty\). The limits are finite and distinct, and they solve the equations with \(F\).

The formulas \eqref{eq:logL} and \eqref{eq:Eroots} for these limits are proved in Lemma~\ref{lem:rationalTQ}.
\end{proof}

We fix one such list for each \(N\). We do not need that it is unique.

\subsection{The counting function}\label{ssec:counting}

For \(a>0\) let \(C_a(x)=\frac a{\pi(x^2+a^2)}\). Let \(s=p'/(2\pi)=C_{1/2}\), \(K_1=v'/(2\pi)=C_1\) and
\begin{equation*}
 \rho(x)=\frac1{2\cosh\pi x},\qquad P(x)=\int_0^x\rho,\qquad R=C_{1/2}*\rho .
\end{equation*}
With \(\widehat h(t)=\int\ee^{\ii tx}h(x)\,\dd x\) we have \(\widehat C_a(t)=\ee^{-a|t|}\) and \(\widehat\rho(t)=1/(2\cosh\frac t2)\). Hence
\begin{equation}\label{eq:resolvent}
 \rho+K_1*\rho=s,\qquad R+K_1*R=K_1,\qquad\widehat R(t)=\frac1{1+\ee^{|t|}} .
\end{equation}
The function \(R\) is even, continuous and positive, and \(\int R=\frac12\). For every \(j\ge0\)
\begin{equation}\label{eq:Rdecay}
 |R^{(j)}(x)|\le C_j(1+|x|)^{-2-j}.
\end{equation}
To see this, split the integral \(\int C_{1/2}^{(j)}(x-y)\rho(y)\,\dd y\) at \(|y|=|x|/2\). In particular \(\int|xR'(x)|\,\dd x<\infty\).

Let \(\mu=\sum_j\delta_{u_j}\), \(B(x)=\#\{j:u_j<x\}-\frac n2\) and \(e=F-B\). The function \(e\) is bounded, and odd up to its values at the \(u_j\). Its derivative is the finite signed measure \(F'\dd x-\mu\), and \(F'=Ns-K_1*\mu\). We insert \(\mu=F'\dd x-e'\) and convolve with \(\delta_0-R\), which inverts the convolution with \(\delta_0+K_1\) by \eqref{eq:resolvent}. Since \(F\), \(P\) and \(R*e\) are odd, this gives
\begin{equation}\label{eq:NLIE}
 F=NP+R*e,\qquad\mu=N\rho\,\dd x-e'+(R'*e)\,\dd x,\qquad e(+\infty)=k .
\end{equation}
The last equation is \(F(+\infty)=\frac{N-n}2\). By Lemma~\ref{lem:roots}, \(e(u_j-0)=\frac12\) and \(e(u_j+0)=-\frac12\).

\begin{lemma}\label{lem:bounded}
\(\|e\|_\infty\le C\) with a constant that depends only on \(k\).
\end{lemma}

\begin{proof}
Let \(M_e=\|e\|_\infty\), and suppose \(M_e>\max(k,\frac12)\). By oddness and the limits at the \(u_j\) and at \(\pm\infty\), there is a point \(x\) in the interior of a gap \((x_-,x_+)\) between consecutive roots, with \(x_\pm=\pm\infty\) allowed, such that \(e(x)=M_e\). On the gap \(B\) is constant and \(NP\) increasing. So for \(x<y<x_+\)
\begin{equation*}
 e(y)-e(x)\ge(R*e)(y)-(R*e)(x)\ge-2\cdot\tfrac12M_e ,
\end{equation*}
and \(e\ge0\) on \((x,x_+)\). If \(x_+=\infty\), then \((R*e)(+\infty)=\frac k2\) by dominated convergence, and \(y\to\infty\) gives \(M_e-k\le\frac{M_e}2-\frac k2\), a contradiction. So \(x_+<\infty\), and \(y\to x_+\) gives
\begin{equation*}
 M_e-\tfrac12\le(R*e)(x)-(R*e)(x_+).
\end{equation*}
If \(x_+-x\ge1\), then \(e\ge0\) on \((x_+-1,x_+)\), so \((R*e)(x_+)\ge-M_e(\frac12-\int_0^1R)\), and the right side is at most \((1-\int_0^1R)M_e\). If \(x_+-x<1\), both functions \(R(x-\cdot)\) and \(R(x_+-\cdot)\) are at least \(m_*=\min_{[-1,1]}R>0\) on \([x,x+1]\). So their distance in \(L^1\) is at most \(1-2m_*\), and the right side is at most \((1-2m_*)M_e\). With \(\eta=\min(\int_0^1R,2m_*)>0\) we get \(M_e\le\frac1{2\eta}\).
\end{proof}

By \eqref{eq:NLIE}, \eqref{eq:Rdecay} and the lemma
\begin{equation}\label{eq:Fj}
 F^{(j)}=NP^{(j)}+O(1)\quad(j\ge0),\qquad D=\frac N2+O(1),\qquad\sup_x|B(x)-NP(x)|=O(1).
\end{equation}
Let \(X=\frac{\log N}{2\pi}\). On \([-X-1,X+1]\) we have \(N\rho\ge\kappa\sqrt N\), so \(F'>0\) for large \(N\). For \(|x|\le X\) both intervals \((x-1,x)\) and \((x,x+1)\) contain at least \(\kappa\sqrt N-C\) roots. So a point \(x\in[-X,X]\) that is not a root lies between two consecutive roots, and \(F\) is increasing between them. The equations \(F(u_j)=j-\frac{n+1}2\) then give
\begin{equation}\label{eq:saw}
 e(x)=S_\delta(F(x)),\qquad S_0(u)=u-\lfloor u+\tfrac12\rfloor,\quad S_1(u)=u-\lfloor u\rfloor-\tfrac12 .
\end{equation}
Let \(J_\delta\) be the continuous periodic primitive of \(S_\delta\) with mean zero. We have \(S_0(u)=u\) near \(0\) and \(S_1(u)=u-\frac12\) on \((0,1)\), so
\begin{equation}\label{eq:J}
 J_\delta(0)=-\tfrac1{24}+\tfrac\delta8 .
\end{equation}
For \(\varphi\in C^\infty_c(\R)\), an integration by parts gives \(\int e\varphi=-\int J_\delta(F)(\varphi/F')'=O(1/N)\). As \(\|e\|_\infty\) is bounded, \(e\to0\) weakly-\(*\) in \(L^\infty(\R)\).

\begin{lemma}\label{lem:halfline}
\(\displaystyle N\int_0^\infty e\rho\,\dd x=\frac{k^2}4-\frac\delta8+o(1).\)
\end{lemma}

\begin{proof}
Between two roots \(e^2/2\) is a primitive of \(eF'\), and it is continuous at the roots. Its value at \(0+\) is \(\frac\delta8\). So \eqref{eq:NLIE} gives
\begin{equation*}
 \frac{k^2}2-\frac\delta8=\int_0^\infty eF'\,\dd x=N\int_0^\infty e\rho\,\dd x+\int_0^\infty e\,(R'*e)\,\dd x .
\end{equation*}
The last integral converges absolutely at fixed \(N\), because \(R'*e=F'-N\rho\) is integrable. We restrict the outer variable to \(0<x<A\) and split the inner integral. The part with \(0<y<A\) is zero, because \(R'\) is odd. In the part with \(y>A\) put \(x=A-u\) and \(y=A+w\). As \(A\to\infty\) it tends to
\begin{equation*}
 k^2\int_0^\infty\!\!\int_0^\infty R'(-u-w)\,\dd u\,\dd w=-k^2\int_0^\infty rR'(r)\,\dd r=k^2\int_0^\infty R=\frac{k^2}4
\end{equation*}
by dominated convergence, since \(\int r|R'(r)|\dd r<\infty\). The part with \(y<0\) tends to \(\iint_{x>0>y}e(x)R'(x-y)e(y)\,\dd x\,\dd y\). The kernel is integrable on this quadrant. We approximate it in \(L^1\) by finite sums of products of functions of one variable. As \(e\) is bounded and tends to zero weakly-\(*\), this part is \(o(1)\) as \(N\to\infty\).
\end{proof}

\subsection{Proof of Proposition~\ref{prop:perron}}\label{ssec:perronproof}

Since \(f=\pi\int_0^1C_a\,\dd a\), we have \(f\in L^1(\R)\). The function \(g=f-R*f\) has the transform
\begin{equation}\label{eq:g}
 \widehat g(t)=\frac{\pi(1-\ee^{-|t|})}{|t|}\cdot\frac1{1+\ee^{-|t|}}=\frac\pi{|t|}\tanh\frac{|t|}2,\qquad\text{so}\quad g(x)=\log\Bigl|\coth\frac{\pi x}2\Bigr| .
\end{equation}
For the last equation expand the logarithm as \(2\sum_{m\text{ odd}}\frac1m\ee^{-m\pi|x|}\). The transform of the sum is \(4\pi\sum_{m\ge1\text{ odd}}(m^2\pi^2+t^2)^{-1}\), which is the partial fraction expansion of \(\frac\pi t\tanh\frac t2\). On \(x>0\) we have \(g'(x)=-\pi\csch\pi x\), and we write
\begin{equation}\label{eq:h}
 g'=-2\pi\rho+h,\qquad h(x)=\pi\bigl(\sech\pi x-\csch\pi x\bigr).
\end{equation}
So \(h(x)=-\frac1x+\pi+O(x)\) at zero, with an analytic remainder. For \(x\ge1\) the function \(h\) and its first two derivatives are \(O(\rho^3)\).

\emph{An exact formula.} Note that \(f_0=\int f\rho\). For fixed large \(N\)
\begin{equation}\label{eq:exact}
 \log\Lambda_k-Nf_0=\log2-4\pi\int_0^\infty e\rho\,\dd x+\lim_{\epsilon\to0}\Bigl[\delta\log(\pi D\epsilon)+2\int_\epsilon^\infty eh\,\dd x\Bigr].
\end{equation}
To prove this, we integrate \(f\) over \(|x|>\epsilon\) against \(\mu\) in \eqref{eq:NLIE}. The term \(-fe'\) gives \(2f(\epsilon)e(\epsilon)+2\int_\epsilon^\infty f'e\,\dd x\), and the boundary term is \(\delta\log\epsilon+o(1)\), because \(e(0+)=-\frac\delta2\) and because \(e\) is smooth near \(0\) if \(\delta=0\). As \(f\in L^1\) and \(R'*e\) is bounded, the term with \(f\,(R'*e)\) converges to the integral over \(\R\). By Fubini this is \(-\int(R*f)'e\,\dd x=-2\int_0^\infty(R*f)'e\,\dd x\), and \((R*f)'\) is bounded. With \eqref{eq:logL} and \eqref{eq:h} we obtain \eqref{eq:exact}.

\emph{The singularity at zero.} Let \(\chi\) be a smooth function on \([0,\infty)\) with \(\chi=1\) near \(0\) and \(\chi=0\) on \([\frac32,\infty)\). Put \(b_N=h+\chi F'/F\) on \((0,2]\) and \(b_N=h\) on \((2,\infty)\). By \eqref{eq:Fj} the even functions \(F(x)/(Nx)\) are bounded below on \([0,2]\) and have bounded derivatives of each fixed order, uniformly in \(N\). As \(F\) is odd, \(F'/F=\frac1x+O(x)\). So \(b_N\) is bounded in \(C^2([0,2])\), and \(b_N(0)=\pi\). By \eqref{eq:saw}
\begin{equation*}
 \int_\epsilon^2e\,\chi\frac{F'}F\,\dd x=\int_{F(\epsilon)}^\infty S_\delta(u)\,\frac{\dd u}u+O(N^{-2}).
\end{equation*}
Indeed, after the substitution \(u=F(x)\) the difference of the two integrals is the integral of \(S_\delta\) against \((\chi(F^{-1}(u))-1)/u\), where we put \(\chi(F^{-1}(u))=0\) for \(u\ge F(2)\). This function vanishes for \(u\le\kappa N\), and its second derivative is \(O(N^{-3})\) for \(\kappa N\le u\le F(2)\) and \(O(u^{-3})\) beyond. Two integrations by parts with bounded periodic primitives of mean zero give the bound. For integers \(m\) and \(0<\eta<1\)
\begin{align*}
 \int_0^mS_0(u)\frac{\dd u}u&=m-m\log m+\sum_{j=1}^m\log\bigl(j-\tfrac12\bigr)\longrightarrow\tfrac12\log2,\\
 \int_\eta^mS_1(u)\frac{\dd u}u&=m-\eta-\bigl(m-\tfrac12\bigr)\log m+\log((m-1)!)+\tfrac12\log\eta\longrightarrow\tfrac12\log(2\pi\eta)-\eta
\end{align*}
as \(m\to\infty\), by Stirling's formula. We use this with \(\eta=F(\epsilon)=D\epsilon(1+o(1))\) and obtain
\begin{equation*}
 \log2+\delta\log(\pi D\epsilon)-2\int_\epsilon^2e\,\chi\frac{F'}F\,\dd x=O(N^{-2})+o_\epsilon(1).
\end{equation*}
So \eqref{eq:exact} becomes
\begin{equation}\label{eq:exact2}
 \log\Lambda_k-Nf_0=-4\pi\int_0^\infty e\rho\,\dd x+2\int_0^\infty e\,b_N\,\dd x+O(N^{-2}).
\end{equation}

\emph{A smooth integral.} We need the following also for the energies. Let \(b\) be a function on \([0,\infty)\), possibly depending on \(N\), that is bounded in \(C^2([0,2])\) and satisfies \(|b|+|b'|+|b''|\le C\rho^3\) on \([1,\infty)\). Then
\begin{equation}\label{eq:smooth}
 \int_0^\infty e\,b\,\dd x=-J_\delta(0)\,\frac{b(0)}D+O(N^{-3/2}).
\end{equation}
To see this, note first that \(\int_X^\infty|eb|\,\dd x=O(\ee^{-3\pi X})=O(N^{-3/2})\). On \([0,X]\) we have \(F'\ge\kappa N\rho\) and \(F'',F'''=O(N\rho)\) by \eqref{eq:Fj}, because \(N\rho\ge\kappa\sqrt N\). So \(b/F'\) and its first two derivatives are \(O(\rho^2/N)\). By \eqref{eq:saw} and \(F(0)=0\)
\begin{equation*}
 \int_0^Xe\,b\,\dd x=\Bigl[J_\delta(F)\frac b{F'}\Bigr]_0^X-\int_0^XJ_\delta(F)\Bigl(\frac b{F'}\Bigr)'\dd x .
\end{equation*}
The boundary term at \(X\) is \(O(N^{-2})\). In the last integral we integrate by parts once more, with a bounded primitive of \(J_\delta\). The function \((b/F')'/F'\) and its derivative are \(O(\rho/N^2)\), so the integral is \(O(N^{-2})\).

\emph{Conclusion.} We apply \eqref{eq:smooth} to \(b=b_N\). With \(b_N(0)=\pi\), \(D=\frac N2+O(1)\) and \eqref{eq:J}, Lemma~\ref{lem:halfline} and \eqref{eq:exact2} give
\begin{equation*}
 \log\Lambda_k-Nf_0=-\frac{4\pi}N\Bigl(\frac{k^2}4-\frac\delta8\Bigr)+\frac{4\pi}N\Bigl(\frac1{24}-\frac\delta8\Bigr)+o\Bigl(\frac1N\Bigr)=\frac{\pi/6-\pi k^2}N+o\Bigl(\frac1N\Bigr).
\end{equation*}
\qed

The second formula in \eqref{eq:f0} for \(f_0\) follows from \(\int_0^\infty\frac{1-\ee^{-t}}t\frac{\dd t}{2\cosh(t/2)}\), which is \(\int f\rho\) by Parseval's formula. It is not used below.

\subsection{The energies of the ring}\label{ssec:energies}

\begin{proof}[Proof of Theorem~\ref{thm:energy}(a)]
Let \(k\ge0\). In \eqref{eq:Eroots} we have \(2/(4u^2+1)=\pi s(u)\). We integrate \(s\) against \(\mu\). Since \(s\) and \(R'\) are integrable, \(e\) is bounded and \(R'\) is odd, \eqref{eq:NLIE} and Fubini give
\begin{equation*}
 \sum_js(u_j)=N\int s\rho\,\dd x+\int(s-R*s)'e\,\dd x=N\int s\rho\,\dd x+2\int_0^\infty\rho'e\,\dd x ,
\end{equation*}
because \(s-R*s=\rho\) by \eqref{eq:resolvent}, and \(\rho'\) and \(e\) are odd. As \(\rho'=-\pi\rho\tanh\pi x\), we have \(\rho'=-\pi\rho+b\) with \(b=\pi\rho\,(1-\tanh\pi x)\). This function does not depend on \(N\), it is smooth, \(b(0)=\frac\pi2\), and \(b\) and its derivatives are \(O(\rho^3)\). By Lemma~\ref{lem:halfline}, \eqref{eq:smooth} and \eqref{eq:J}
\begin{equation*}
 2\int_0^\infty\rho'e\,\dd x=-\frac{2\pi}N\Bigl(\frac{k^2}4-\frac\delta8\Bigr)+\frac{2\pi}N\Bigl(\frac1{24}-\frac\delta8\Bigr)+o\Bigl(\frac1N\Bigr)=\frac{2\pi}N\Bigl(\frac1{24}-\frac{k^2}4\Bigr)+o\Bigl(\frac1N\Bigr).
\end{equation*}
By Parseval's formula \(\int s\rho\,\dd x=\frac1\pi\int_0^\infty\frac{\ee^{-t}}{1+\ee^{-t}}\,\dd t=\frac{\log2}\pi\). So
\begin{equation*}
 \cE_k(N)=\frac N4-\pi\sum_js(u_j)=N\Bigl(\frac14-\log2\Bigr)-\frac{\pi^2}{12N}+\frac{\pi^2k^2}{2N}+o\Bigl(\frac1N\Bigr).
\end{equation*}
For \(k<0\) use \(\cE_k=\cE_{-k}\).
\end{proof}

The only error without a rate in \eqref{eq:perron} and \eqref{eq:energy} is the one in Lemma~\ref{lem:halfline}.

\section{Loops}\label{sec:loops}

At \(c=2\) the arrow configurations are oriented loops, and these loops are those of the random-cluster model with \(q=4\). This is a case of the correspondence of Baxter, Kelland and Wu \cite{BKW}.

\subsection{Pairings and split edges}\label{ssec:pairings}

In this subsection the grid is any quotient of \(\Z^2\) by a lattice of translations that contains neither \((1,0)\) nor \((0,1)\). Then every vertex has four distinct edges. At each vertex there are two \emph{turns}, that is, two ways to pair each horizontal edge with a vertical one. A \emph{pairing} \(\varpi\) is a choice of a turn at every vertex. It decomposes the edges into closed loops. Let \(\Pl\) be the law on the pairings with probability proportional to \(2^{\#\text{loops}(\varpi)}\). We write \(e\sim f\) if \(e\) and \(f\) lie on one loop.

If we orient all edges, we call a turn compatible with the arrows if each of its pairs consists of one incoming and one outgoing arrow. At a vertex of weight \(2\) both turns are compatible, and at a vertex of weight \(1\) exactly one is. So the weight of an arrow configuration is the number of pairings that are compatible with it. For a given pairing the compatible configurations without split edges are the orientations of the loops. So \(Z=\sum_\varpi2^{\#\text{loops}(\varpi)}\), and
\begin{equation}\label{eq:fair}
\parbox{0.86\textwidth}{\emph{the law of the arrows is obtained from a pairing with the law \(\Pl\) and independent fair orientations of its loops.}}
\end{equation}
For \(c<2\) there is a third pairing, the crossing, with weight \(1-\frac c2\). It is absent here. The proofs in \cite{PeiS} use that its weight is positive only in \cite[Lemma~3.1]{PeiS}. The following lemma replaces it.

\begin{lemma}\label{lem:loops}
\begin{enumerate}
\item[(a)] \(\zeta(S)\le1\) for every finite set \(S\) of split edges.
\item[(b)] Let \(S\) consist of a source at one of the edges \(e\ne f\) and a sink at the other one. Then \(\zeta(S)=\frac12\Pl(e\sim f)\). If \(s_e,s_f\in\{\pm1\}\) are the directions of the arrows at \(e\) and \(f\) with respect to fixed directions, then \(|\EE s_es_f|\le2\zeta(S)\).
\item[(c)] Let \(S'\) arise from \(S\) in \textup{(b)} by moving the split edge at \(e\) to an edge \(e'\ne f\) that has a common vertex with \(e\). Then \(\zeta(S)\le3\,\zeta(S')\).
\item[(d)] If \(e\) and \(f\) are joined by a path of \(l\ge1\) steps between edges with a common vertex, then \(\zeta(S)\ge18^{-l}\) for \(S\) as in \textup{(b)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) A split edge reverses the direction along its loop. So a loop with split edges has exactly one compatible orientation if the charges alternate along it, and none otherwise. Hence
\begin{equation}\label{eq:ZS}
 Z(S)=\sum_\varpi\ \prod_{\text{loops}}(2,\,1\text{ or }0),
\end{equation}
with the factor \(2\) for a loop without split edges, \(1\) for a loop with alternating charges and \(0\) otherwise. This gives (a) and the first part of (b). By \eqref{eq:fair} the conditional mean of \(s_es_f\) given \(\varpi\) is \(\pm1\) if \(e\sim f\), and \(0\) otherwise.

(c) Let \(v\) be a common vertex of \(e\) and \(e'\), and let \(\varpi\) be a pairing with \(e\sim f\) and \(e'\not\sim e\). Let \(\{e,g\}\) and \(\{e',g'\}\) be its two pairs at \(v\). They belong to two different loops, the first of which contains \(f\). Let \(\varpi'\) be the pairing with the other turn at \(v\). If \(e\) and \(e'\) are perpendicular, its pairs at \(v\) are \(\{e,e'\}\) and \(\{g,g'\}\). If \(e\) and \(e'\) are opposite, they are \(\{e,g'\}\) and \(\{e',g\}\). In both cases the two loops are joined to one loop of \(\varpi'\), which contains \(e\), \(e'\) and \(f\). The number of loops decreases by one, so the weight is halved. The map \(\varpi\mapsto\varpi'\) is injective. So \(\Pl(e\sim f,\,e'\not\sim f)\le2\,\Pl(e'\sim f)\), and \(\Pl(e\sim f)\le3\,\Pl(e'\sim f)\).

(d) Let \(e'\ne f\) have a common vertex \(v\) with \(f\). First let them be perpendicular. Exactly one of the two turns at \(v\) contains the pair \(\{e',f\}\). A change of the turn at \(v\) changes the number of loops by at most one. So the pairings with this turn have probability at least \(\frac13\), and \(\zeta\ge\frac16\) for the pair \((e',f)\). Now let \(e'\) and \(f\) be opposite at \(v\). No turn contains the pair \(\{e',f\}\). Let \(g\) be an edge at \(v\) that is perpendicular to both. We have \(\zeta\ge\frac16\) for the pair \((g,f)\), and by (c) \(\zeta\ge\frac1{18}\) for the pair \((e',f)\). In general let \(e=e_0,e_1,\dots,e_l=f\) be the path. We may assume that \(f\) occurs only at its end and that consecutive edges are different. Then \(\zeta\ge\frac1{18}\) for \((e_{l-1},f)\), and the \(l-1\) moves from \(e_{l-1}\) to \(e_0\) cost at most a factor \(3\) each, by (c).
\end{proof}

\subsection{The random-cluster model with \texorpdfstring{\(q=4\)}{q=4}}\label{ssec:fk}

Now let \(N,M\) be even, and colour the faces of \(\TT_{N,M}\) or \(\Z^2\) black and white like a chessboard. Let \(\mathbb L\) be the graph whose vertices are the black faces and whose edges are the vertices of \(\Z^2\). The edge \(v\) joins the two black faces that meet at \(v\). In the plane \(\mathbb L\) is a square lattice with mesh \(\sqrt2\), turned by \(45\) degrees. We call \(v\) open if the turn at \(v\) does not separate these two faces. So a pairing \(\varpi\) is the same as a set of open edges of \(\mathbb L\), and its loops are the interfaces between the clusters and the dual clusters. Let \(\phi\) be the random-cluster measure on \(\mathbb L\) in the plane with \(q=4\) and \(p=\sqrt q/(1+\sqrt q)=\frac23\). This is the critical point, the measure is unique, and there is almost surely neither an infinite cluster nor an infinite dual cluster \cite{DST}. So all loops are finite \(\phi\)-almost surely.

\begin{lemma}\label{lem:fk}
Let \(N,M\to\infty\) through even numbers in any way. Then \(\Pl_{N,M}\to\phi\) on local events, and the law of the arrows at finitely many edges converges to the law that is obtained from the loops under \(\phi\) with independent fair orientations. This limit is the plane law \(\Ppl\) of the arrows.
\end{lemma}

\begin{proof}
\emph{The loops.} Let \(\phi_{N,M}\) be the random-cluster measure on the quotient of \(\mathbb L\), with weights proportional to \(2^{o}4^{\mathsf k}\), where \(o\) is the number of open edges and \(\mathsf k\) the number of clusters. We thicken the graph of black faces and open edges to a surface with boundary. Its boundary components are the loops, and its Euler number is
\begin{equation*}
 \tfrac{NM}2-o=2\mathsf k-2\mathsf g-\#\text{loops},
\end{equation*}
where \(\mathsf g\in\{0,1\}\) is the sum of the genera of its components. So \(2^{\#\text{loops}}=2^{-NM/2}\,4^{-\mathsf g}\,2^o4^{\mathsf k}\), and \(\Pl_{N,M}\) has a density with respect to \(\phi_{N,M}\) with values in \([\frac14,4]\).

For a fixed box the law of \(\phi_{N,M}\) in this box lies stochastically between the free and the wired measures of any larger box that embeds, and both converge to \(\phi\). So \(\phi_{N,M}\to\phi\) on local events. Let \(\nu\) be a limit of \(\Pl_{N,M}\) on local events along a subsequence. Then \(\nu\le4\phi\), and \(\nu\) is invariant under the translations \((x,y)\) with even \(x+y\). The measure \(\phi\) is mixing under these translations. Indeed for increasing local events \(A,B\) and a translation \(\tau\), \(\phi(A)\phi(\tau B)\le\phi(A\cap\tau B)\le\phi^1_\Lambda(A)\,\phi(\tau B)\) if \(\tau B\) is determined outside the box \(\Lambda\), and the wired probability \(\phi^1_\Lambda(A)\) tends to \(\phi(A)\) as \(\Lambda\) grows. So \(\phi\) is ergodic, the density of \(\nu\) is constant, and \(\nu=\phi\).

\emph{The arrows.} Let \(Y\) be a function of the arrows at the edges of a finite set \(E\), with \(|Y|\le1\). Let \(\cL_n\) be the event that a loop through an edge of \(E\) leaves the box \(Q_n(0)\). It is determined by the turns in \(Q_{n+1}(0)\), and \(\phi(\cL_n)\to0\) as \(n\to\infty\). Outside \(\cL_n\) the conditional mean of \(Y\) given \(\varpi\) is a function \(g_n\) of the turns in \(Q_{n+1}(0)\). So \(|\EE_{N,M}Y-\El_{N,M}[g_n\one_{\cL_n^c}]|\le\Pl_{N,M}(\cL_n)\). Letting \(N,M\to\infty\) and then \(n\to\infty\) we get the convergence.

\emph{The plane law.} By the convergence just proved we may let first \(M\) and then \(N\) tend to infinity. By Lemma~\ref{lem:singlet}, \(\PP_{N,M}(k=0)=\Tr T_0^M/\Tr T^M\to1\) as \(M\to\infty\) for each even \(N\). So the limit is that of the laws conditioned on \(k=0\). By \cite[Lemma~A.3(b), (c)]{PeiT}, in the case of an axis and after a rotation by a right angle, the laws conditioned on \(k=0\) converge to \(\Ppl\) in this order of the limits.
\end{proof}

In \cite{PeiT} the plane law is defined with the level lines of the height, following \cite{DKLM}. By the lemma, in the plane
\begin{equation}\label{eq:hloops}
 h(u')-h(u)=\sum_\ell\xi_\ell\,s_\ell(u,u'),\qquad s_\ell(u,u')=\one\{\ell\text{ surrounds }u'\}-\one\{\ell\text{ surrounds }u\},
\end{equation}
where \(\ell\) runs over the loops under \(\phi\) and the signs \(\xi_\ell\) are independent and fair. Only finitely many terms are not zero. The proof of the lemma uses \cite[Lemma~A.3]{PeiT}, which rests on the input \inp R below only. The identity of the two plane laws is also stated in \cite[Lemma~16.2, p.~95]{OAI223}, and for all \(c\in[\sqrt3,2]\) in \cite[Lemma~B.2]{PeiN}.

\section{The Gaussian limit and the torus}\label{sec:torus}

In this section we prove Theorem~\ref{thm:torus}. It is the case \(c=2\) of \cite[Theorems~1, 2, 3 and~5]{PeiT}. Most of the proofs in \cite{PeiT} hold at \(c=2\) as written, and we do not repeat them. Table~\ref{tab:T} says for each statement what was checked. The following points need new arguments, and these are given here in full.
\begin{enumerate}
\item[(1)] The largest eigenvalues. Proposition~\ref{prop:perron} replaces \cite[Section~7]{PeiT}.
\item[(2)] The Gaussian limit in the plane. In \cite{PeiT} it is taken from another preprint. Here we use the subsequential statements of \cite{DKLM} at \(c=2\) and derive the convergence of the moments of smooth averages from them (Section~\ref{ssec:gauss}).
\item[(3)] The variance. We first run the argument of \cite{PeiT} along special sequences of tori. This gives the variance, and the variance gives the full limit in the plane (Section~\ref{ssec:variance}).
\end{enumerate}

\subsection{Level lines and approximate independence}\label{ssec:R}

We use the marks, the spins and the notation of \cite[Section~2.1]{PeiT}. The weights of the marks are \(1,1\) and \(c-1=1\) at \(c=2\), and an edge at which both pairs of heights are equal is open with probability \(\frac12\). In particular all weights are positive, which is what \cite{PeiT} uses. The four statements \inp{R1}--\inp{R4} on level lines, that is the Markov property, positive association, circuits at every scale with a probability bounded below, and the plane limit, are taken in \cite[Section~2.2]{PeiT} from \cite{DKLM,DKMO}. The sources include \(c=2\), and the additional arguments in \cite[Appendix~A]{PeiT} are valid at \(c=2\) as written. The same holds for the approximate independence \inp Q in the plane, which is proved in \cite[Appendix~B]{PeiT} following \cite{ADHLM}. None of these statements uses a Gaussian limit. So the following parts of \cite{PeiT} are available at \(c=2\): Sections~3, 4.1 to 4.4 and~6, and Appendices~A and~B. We use in particular the moment bound \cite[(4.6)]{PeiT} in the plane. If \(T\) is the height at a certain face near a box of side \(s\) and \(f_1,\dots,f_n\) are faces in this box, then
\begin{equation}\label{eq:npoint}
 \Bigl|\Epl\prod_{l\le n}(h(f_l)-T)\Bigr|\le C_n\bigl(1+\log(s/\max(d,1))\bigr)^n,\qquad d=\min\bigl(s,\min_{l\ne m}|f_l-f_m|\bigr).
\end{equation}

\subsection{Gaussian sequences}\label{ssec:gauss}

For \(\delta>0\) let \(h_\delta(x)=h(x/\delta)\). Let \(D_n\) be the open set of the \(u=(u_1,u_1',\dots,u_n,u_n')\in(\R^2)^{2n}\) with \(\{u_i,u_i'\}\cap\{u_j,u_j'\}=\emptyset\) for \(i\ne j\), and let
\begin{equation*}
 \Phi_n^{(\delta)}(u)=\Epl\prod_{i=1}^n\bigl(h_\delta(u_i')-h_\delta(u_i)\bigr).
\end{equation*}
Let \(\Psi_n\) be the same correlation for the free field in the plane with the covariance \(G(x,y)=-\frac1{2\pi}\log|x-y|\), that is
\begin{equation}\label{eq:Psi}
 \Psi_n(u)=\sum_{a}\ (-1)^{\#\{i:\,a_i=u_i\}}\sum_\pi\ \prod_{\{i,j\}\in\pi}G(a_i,a_j),
\end{equation}
where \(a_i\in\{u_i,u_i'\}\) and \(\pi\) runs over the pairings of \(\{1,\dots,n\}\). For odd \(n\) both functions vanish.

\begin{definition}
A sequence \(\delta_i\to0\) is \emph{Gaussian with constant \(\sigma\in(0,\infty)\)} if for every \(n\) \(\Phi_n^{(\delta_i)}\to\sigma^n\Psi_n\) uniformly on compact subsets of \(D_n\).
\end{definition}

\begin{lemma}\label{lem:gauss}
\begin{enumerate}
\item[(a)] There are Gaussian sequences.
\item[(b)] Suppose that all Gaussian sequences have the same constant \(\sigma_0\). Then \(\Phi_n^{(\delta)}\to\sigma_0^n\Psi_n\) as \(\delta\to0\), uniformly on compact subsets of \(D_n\), for every \(n\).
\item[(c)] If \((\delta_i)\) is Gaussian with constant \(\sigma\) and \(\rho_i/\delta_i\to x\in(0,\infty)\), then \((\rho_i)\) is Gaussian with constant \(\sigma\).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The inputs.} By \cite[Theorem~6.1, p.~22]{DKLM} one of two cases holds. Either \(\Phi_2^{(\delta)}\to\sigma^2\Psi_2\) locally uniformly on \(D_2\) as \(\delta\to0\), for some \(\sigma\ge0\). Or there are two sequences along which \(\Phi_2^{(\delta)}\) converges in this sense to \(\sigma^2\Psi_2\) and to \(\sigma'^2\Psi_2\) with \(\sigma\ne\sigma'\). By \cite[Theorem~7.1, p.~38]{DKLM}, if \(\Phi_2^{(\delta_i)}\to\sigma^2\Psi_2\) locally uniformly along a sequence, then \(\Phi_n^{(\delta_i)}\to\sigma^n\Psi_n\) locally uniformly for every \(n\). The proofs of these theorems at \(c=2\) use the following statements at \(c=2\): the regularity and mixing estimates \cite[Theorem~4.5, Corollaries~4.6 and~4.7, Theorem~4.8]{DKLM}, the spectral representation \cite[Theorems~4.12 and~4.15]{DKLM}, and the invariance of the limits under all isometries of the plane \cite[Theorem~4.1]{DKLM}, which at \(c=2\) is \cite[Theorem~16.1, p.~95]{OAI223}. See Section~\ref{ssec:inputs} for how we checked these inputs.

Two steps should be read as follows at \(c=2\). In step~2 of the proof of \cite[Lemma~6.4]{DKLM}, with \(\alpha\) and \(\ell\) as in \cite[(55)]{DKLM}, let \(k\) be the largest even integer that is at most \(\frac1{4\alpha}\). Then \(8k\ge\frac2\alpha-16\ge\frac\pi{2\alpha}\ge\ell\) for \(\alpha\le0.026\), and larger \(\alpha\) belong to finitely many dyadic pieces, for which no decay is needed. In the proof of \cite[Lemma~7.4]{DKLM} use only shifts by an even number of steps. Then the operator in the spectral representation is a square and has no negative eigenvalues, and the equicontinuity of the correlations gives the statement for all shifts.

\emph{The constant is positive.} Let \(u_1,u_2\) be points at a small distance \(r\), and let \(u_1',u_2'\) be fixed points at a distance of order one from \(u_1,u_2\) and from each other. By \eqref{eq:hloops}, \(\Phi_2^{(\delta)}(u)\) is the mean of \(\sum_\ell s_\ell(1)s_\ell(2)\), where \(s_\ell(i)=s_\ell(u_i/\delta,u_i'/\delta)\). If \(s_\ell(1)s_\ell(2)=-1\), then \(\ell\) surrounds \(u_2\) and \(u_1'\) and neither \(u_1\) nor \(u_2'\), or the same with the indices \(1\) and \(2\) exchanged. So it meets the ball of radius \(2r\) about \(u_2\) and leaves a fixed ball. The mean number of such loops is bounded, uniformly in \(\delta\) and \(r\). Indeed by the box-crossing estimates of \cite{DST}, which hold for all boundary conditions, the number of clusters that cross an annulus with ratio two has an exponential tail: we explore the crossing clusters one after the other, and in the rest of the annulus there is always a dual circuit with a probability bounded below. The number of crossing loops is at most the number of these clusters.

In \(\lfloor c_1\log(1/r)\rfloor\) disjoint annuli around \(u_2\), at scales between \(r\) and \(1\), the estimates of \cite{DST} also give with a probability of at least \(p_1>0\) each a dual circuit inside an open circuit. Between the two circuits there is a loop that surrounds \(u_1,u_2\) and neither \(u_1'\) nor \(u_2'\), and it contributes \(+1\). So \(\Phi_2^{(\delta)}(u)\ge p_1\lfloor c_1\log(1/r)\rfloor-C\) for \(\delta\) small compared with \(r\). For small \(r\) this is positive, and no limit along a sequence is zero. So \(\sigma>0\) in both theorems, and (a) follows.

(b) In the second case of the first theorem there would be two Gaussian sequences with different constants, by the second theorem. So the first case holds, with \(\sigma=\sigma_0\), and the second theorem applies to every sequence \(\delta_i\to0\).

(c) We have \(\Phi_n^{(\rho_i)}(u)=\Phi_n^{(\delta_i)}((\delta_i/\rho_i)u)\). If \(u\) runs over a compact subset of \(D_n\), the points \((\delta_i/\rho_i)u\) stay in a compact subset of \(D_n\) for large \(i\). So \(\Phi_n^{(\rho_i)}(u)\to\sigma^n\Psi_n(u/x)\) uniformly. A scaling adds a constant to \(G\), and in \eqref{eq:Psi} the sum over the two values of one \(a_i\) removes every term that does not depend on \(a_i\). Hence \(\Psi_n(u/x)=\Psi_n(u)\).
\end{proof}

According to the remark after \cite[Theorem~6.1]{DKLM}, that theorem does not say that every sequence has a Gaussian subsequence. So (a) speaks of some sequences only, and the order of the argument below matters.

\begin{proposition}[Smooth averages]\label{prop:averages}
Let \((\delta_i)\) be Gaussian with constant \(\sigma\), and let \(K(x,y)=-\frac{\sigma^2}{2\pi}\log|x-y|\). Fix a box \(B\subset\R^2\), \(A<\infty\) and \(n\ge1\). With \(\delta=\delta_i\to0\)
\begin{equation}\label{eq:averages}
 \sup\Bigl|\Epl\prod_{l=1}^n\int h_\delta g_l-\sum_\pi\prod_{\{l,m\}\in\pi}\iint K(x,y)\,g_l(x)g_m(y)\,\dd x\,\dd y\Bigr|\longrightarrow0,
\end{equation}
where the supremum is over all measurable \(g_1,\dots,g_n\) with \(|g_l|\le A\), support in \(B\) and \(\int g_l=0\). So for every family of such functions with common \(A\) and \(B\), and every finite number of them, the variables \(\int h_\delta g_l\) converge in law and with all moments to centred Gaussian variables with the covariance \(\iint K g_lg_m\), and the convergence of the moments is uniform.
\end{proposition}

\begin{proof}
The law of the increments of \(h\) is invariant under \(h\mapsto-h\). So let \(n\) be even.

\emph{A bound that does not depend on \(\delta\).} Let \(A_B\) be the side of \(B\), and let \(\delta\le A_B\). The image of \(B\) under \(x\mapsto x/\delta\) lies in a lattice box of side \(s=A_B/\delta+2\le3A_B/\delta\). Let \(x_1,\dots,x_n,y_1,\dots,y_n\) be different points of \(B\) with minimal distance \(d_0\). We write
\begin{equation*}
 h_\delta(x_l)-h_\delta(y_l)=(h_\delta(x_l)-T)-(h_\delta(y_l)-T)
\end{equation*}
and expand the product over \(l\) into \(2^n\) terms of the form \eqref{eq:npoint}, for faces with mutual distances of at least \(d_0/\delta-2\). If \(d_0\ge4\delta\), then \(d\ge\min(s,d_0/2\delta)\). If \(d_0<4\delta\), then \(\max(d,1)\ge d_0/4\delta\). As \(d_0\le2A_B\), in both cases \(s/\max(d,1)\le12A_B/d_0\). So
\begin{equation}\label{eq:Gn}
 \bigl|\Phi_n^{(\delta)}(y_1,x_1,\dots,y_n,x_n)\bigr|\le2^nC_n\Bigl(1+\log\frac{12A_B}{d_0}\Bigr)^n\qquad(0<\delta\le A_B).
\end{equation}
The set of the points of \(B^{2n}\) with \(d_0<r\) has a volume of at most \(Cr^2\). So the right side of \eqref{eq:Gn} is integrable on \(B^{2n}\).

\emph{The limit.} Let \(\chi\) be a smooth probability density with support in \(B\). As \(\int g_l=0\),
\begin{equation*}
 \int h_\delta g_l=\iint\bigl(h_\delta(x)-h_\delta(y)\bigr)\,g_l(x)\chi(y)\,\dd x\,\dd y .
\end{equation*}
So \(\Epl\prod_l\int h_\delta g_l\) is the integral over \(B^{2n}\) of \(\Phi_n^{(\delta)}(y_1,x_1,\dots,y_n,x_n)\prod_lg_l(x_l)\chi(y_l)\). Fubini's theorem applies, because the increments are bounded for fixed \(\delta\). Almost every point of \(B^{2n}\) lies in \(D_n\). By \eqref{eq:Gn} and dominated convergence \(\int_{B^{2n}}|\Phi_n^{(\delta_i)}-\sigma^n\Psi_n|\to0\), and this gives the convergence to the integral of \(\sigma^n\Psi_n\prod_lg_l(x_l)\chi(y_l)\), uniformly in the \(g_l\). We insert \eqref{eq:Psi}. A term with \(a_l=y_l\) for some \(l\) contains the factor \(\int g_l=0\). There remain the terms with \(a_l=x_l\) for all \(l\), and their sum is the second expression in \eqref{eq:averages}.

\emph{The law.} This expression is the mixed moment of centred Gaussian variables with the covariance \(\iint Kg_lg_m\). A Gaussian law is determined by its moments, so the moments give the convergence in law.
\end{proof}

The next statement is the input \inp H of \cite{PeiT}. For a face \(x\) let \(D_Rh(x)\) be the difference of \(h(x)\) and the mean of \(h\) over the circle of radius \(R\) about \(x\), and let \(\mathcal F\) be generated by the differences of \(h\) outside a box around \(x\) with sides \(8R+O(1)\) as in \cite[(2.7), (2.8)]{PeiT}.

\begin{proposition}[Approximate harmonicity]\label{prop:harm}
Let \((\delta_i)\) be Gaussian and \(R_i\delta_i\to x\in(0,\infty)\). Then \(\Epl|\Epl[D_{R}h(x)\mid\mathcal F]|^q\to0\) along \(R=R_i\) for every \(q<\infty\). If all sequences \(\delta_i\to0\) are Gaussian with one constant, this holds as \(R\to\infty\).
\end{proposition}

\begin{proof}
This is \cite[Theorem~2.5]{ADHLM}, with the proof in \cite[Appendix~C]{PeiT}. In that proof the plane limit is used at one place only, the proof of \cite[Lemma~C.3]{PeiT}, with \(n=2\) and the mesh \(\delta=1/R\). By Lemma~\ref{lem:gauss}(c) the sequence \((1/R_i)\) is Gaussian. The constant \(\sigma^2\) is a common factor there. All other statements in \cite[Appendix~C]{PeiT} have the form ``for \(\delta<\delta_0\)'' and do not use the plane limit. They hold at \(c=2\), see Table~\ref{tab:T}.
\end{proof}

\subsection{The variance}\label{ssec:variance}

Let \((\delta_i)\) be Gaussian with constant \(\sigma\), and put \(\theta'=2/\sigma^2\). Let \(n_i\) be the even integer closest to \(1/\delta_i\). Up to the end of the proof of Proposition~\ref{prop:variance} we consider only tori with even sides and
\begin{equation}\label{eq:special}
 N/n_i\to x\in(0,\infty),\qquad M/n_i\to y\in(0,\infty).
\end{equation}
By Lemma~\ref{lem:gauss}(c) the sequences \(1/N\) and \(1/M\) are Gaussian for such tori, with the same constant. Proposition~\ref{prop:averages} holds with the mesh \(1/N\), and Proposition~\ref{prop:harm} with \(R=\rho N\) for every fixed \(\rho>0\).

\emph{The field in one sector.} The proof of \cite[Proposition~5.1]{PeiT} uses the plane limit in two ways. The harmonicity \inp H is used in \cite[Proposition~4.8]{PeiT} with \(R=\rho N\) and fixed \(\rho\). The limit of smooth averages is used for finitely many functions of \(x/N\) that vary in a compact family as \(M/N\) converges. So this proof is valid for the tori \eqref{eq:special}. It shows the following. If the periods \((2k,2m)\) have a positive limiting probability along a subsequence, then the field \(X\) of \eqref{eq:VX}, given these periods, converges to the free field on the torus with \(\frac2{\theta'}\) in place of \(\frac2\pi\).

\emph{The weights of the sectors.} For \(t>0\) let \(D(t)=\sqrt{\theta'/(\pi t)}\,\eta(\ii t)^{-2}\). This is the function \cite[(8.1)]{PeiT}, and \(D(t)=D(1/t)\).

\begin{lemma}\label{lem:sectors}
After passing to a subsequence of \((\delta_i)\) there are continuous functions \(W_{km}\) on \((0,\infty)^2\), even in \(k\) and in \(m\), such that \(\ee^{-f_0NM}Z_{km}(N,M)\to W_{km}(x,y)\) for all \(k,m\in\Z\), all \(x,y>0\) and all tori \eqref{eq:special}. The functions
\begin{equation*}
 C_{km}(x,y)=\frac{W_{km}(x,y)}{D(y/x)\,\ee^{-\pi k^2y/x-\theta'm^2x/y}}
\end{equation*}
have the following properties.
\begin{enumerate}
\item[(a)] \(C_{km}(x,y)=C_{mk}(y,x)\,\exp\bigl[(\pi-\theta')(k^2y/x-m^2x/y)\bigr]\).
\item[(b)] For all \(x,t>0\) and \(k\in\Z\) there is a finite positive measure \(\nu_{k,x,t}\) on \(\R/2\pi\Z\) with \(C_{km}(x,xt)=\int\ee^{\ii mq}\,\nu_{k,x,t}(\dd q)\) for all \(m\in\Z\). For fixed \(k\) and \(x\) it decreases in \(t\), and \(\nu_{k,x,t}\ge\delta_0\), the unit mass at \(q=0\). So \(C_{k0}\ge1\), \(0\le C_{km}\le C_{k0}\), and \(C_{k0}(x,y)\) does not increase in \(y\).
\end{enumerate}
\end{lemma}

\begin{proof}
The first statement is \cite[Lemma~8.1]{PeiT} for the sequence \((n_i)\). The proof uses the tightness of the periods, the trace bound \cite[(6.2)]{PeiT} and the eigenvalues, that is Proposition~\ref{prop:perron} in place of \cite[Proposition~7.1]{PeiT}. Since \(\sum_mZ_{km}=\Tr T_k^M\), the eigenvalues enter with the constant \(\pi\) in front of \(k^2\).

(a) A rotation by a right angle gives \(Z_{km}(N,M)=Z_{mk}(M,N)\), so \(W_{km}(x,y)=W_{mk}(y,x)\). As \(D(y/x)=D(x/y)\), this says
\begin{equation*}
 C_{km}(x,y)\,\ee^{-\pi k^2y/x-\theta'm^2x/y}=C_{mk}(y,x)\,\ee^{-\pi m^2x/y-\theta'k^2y/x}.
\end{equation*}

(b) In \cite[Lemma~8.2]{PeiT} the tori are cut along horizontal lines into cylinders of heights close to \(sN\) and \(s'N\). The tori that occur have \(N/n_i\to x\) and \(M/n_i\to x(s+s')\), so they are of the form \eqref{eq:special}. The field in a sector enters with the constant \(\theta'\) and the weight of a sector with the first statement. The result is that for finitely many \(s_a>0\), \(j_a\in\Z\) and \(c_a\in\C\)
\begin{equation*}
 \sum_{a,b}c_a\overline{c_b}\,C_{k,\,j_a-j_b}\bigl(x,x(s_a+s_b)\bigr)\ge0 .
\end{equation*}
By \cite[Lemma~8.1(c)]{PeiT}, \(\sum_mW_{km}(x,xt)=\ee^{\pi t/6-\pi tk^2}\lim\Lambda_k^{-M}\Tr T_k^M\). \cite[Lemma~8.3]{PeiT} deduces (b) from this inequality and from the fact that \(\Lambda_k^{-M}\Tr T_k^M\) is at least one and does not increase in even \(M\). It concerns only the limit functions. In it the constant in front of \(k^2\) is \(\pi\).
\end{proof}

\begin{proposition}\label{prop:variance}
Every Gaussian sequence has the constant \(\sigma^2=\frac2\pi\). So
\begin{equation}\label{eq:fullplane}
 \Phi_n^{(\delta)}\to\Bigl(\frac2\pi\Bigr)^{n/2}\Psi_n\quad\text{as }\delta\to0,\text{ uniformly on compact subsets of }D_n,
\end{equation}
and Propositions~\textup{\ref{prop:averages}} and~\textup{\ref{prop:harm}} hold as \(\delta\to0\) and \(R\to\infty\), with \(K(x,y)=-\frac1{\pi^2}\log|x-y|\).
\end{proposition}

\begin{proof}
Let \((\delta_i)\) be Gaussian with constant \(\sigma\), and take the functions of Lemma~\ref{lem:sectors}. By (a) and (b) \(C_{00}(x,1)=C_{00}(1,x)\) does not increase in \(x\).

\emph{First step: \(\theta'\le\pi\).} For \(x\ge1\)
\begin{equation*}
 \ee^{(\theta'-\pi)x}\le\ee^{(\theta'-\pi)x}\,C_{10}(1,x)=C_{01}(x,1)\le C_{00}(x,1)\le C_{00}(1,1)<\infty .
\end{equation*}
Let \(x\to\infty\).

\emph{Second step: \(\theta'\ge\pi\).} Suppose that \(\theta'<\pi\). For \(m\ge1\)
\begin{equation*}
 0\le C_{0m}(x,1)=\ee^{-(\pi-\theta')m^2x}\,C_{m0}(1,x)\le\ee^{-(\pi-\theta')m^2x}\,C_{m0}(1,1)\longrightarrow0\qquad(1\le x\to\infty).
\end{equation*}
Let \(A\ge1\) be an integer. The Fej\'er kernel \(\sum_{|m|<A}(1-|m|/A)\,\ee^{\ii mq}\) is nonnegative and equals \(A\) at \(q=0\). We integrate it against \(\nu_{0,x,1/x}\ge\delta_0\) and get
\begin{equation*}
 C_{00}(1,1)+2\sum_{m=1}^{A-1}\Bigl(1-\frac mA\Bigr)C_{0m}(x,1)\ge A\qquad(x\ge1).
\end{equation*}
As \(x\to\infty\) this gives \(C_{00}(1,1)\ge A\) for every \(A\), a contradiction. So \(\theta'=\pi\) and \(\sigma^2=\frac2\pi\).

This holds for every Gaussian sequence. By Lemma~\ref{lem:gauss}(b) we get \eqref{eq:fullplane}. Then every sequence \(\delta_i\to0\) is Gaussian with this constant, and the last statement follows.
\end{proof}

The value \(\frac2\pi\) is that of \cite{DKLM}, where it is obtained from the second derivative of the free energy with respect to the slope \cite[Theorems~4.3 and~4.4]{DKLM}. We do not use these two theorems.

\subsection{Proof of Theorem~\ref{thm:torus}}\label{ssec:torusproof}

By Proposition~\ref{prop:variance} the inputs \inp P and \inp H of \cite{PeiT} hold at \(c=2\) without a restriction to sequences, and with \(\sigma^2=\frac2\pi\). By Proposition~\ref{prop:perron} the eigenvalues have the expansion that is used in \cite{PeiT}. The later sections of \cite{PeiT} use only this expansion for fixed \(k\), with the error \(o(1/N)\), and never uniformly in \(k\). So \cite[Section~8.4]{PeiT} gives the convergence of \(\ee^{-f_0NM}Z_{km}(N,M)\) in \(\ell^1(\Z^2)\) to \(\tau^{-1/2}\eta(\ii\tau)^{-2}\ee^{-\pi(\tau k^2+m^2/\tau)}\). By summation this gives (a) for even \(M\), because \(\tau^{-1/2}\sum_m\ee^{-\pi m^2/\tau}=\sum_j\ee^{-\pi\tau j^2}\), and the law of \((k,m)\) in (b). Then \cite[Proposition~5.1]{PeiT} gives the limit of \(X\) and \cite[Proposition~9.1]{PeiT} that of \(\langle V\rangle\), so (b) follows. \cite[Sections~9.2 to~9.5]{PeiT} give the spectrum in (c). The labels with the same value \(E\) are treated together there, so the additional coincidences in \eqref{eq:list} at \(\theta=\pi\) do no harm. Finally \cite[Section~9.6]{PeiT} gives (a) for odd \(M\). It uses the even height \(M-1\), the limit \(\ee^{-f_0N}\Lambda_0\to1\), and (c). \qed

No step uses a rate of convergence in \(N\) or \(R\) for a limit that comes from the plane. The exponential rates in \cite{PeiT} are rates in the aspect ratio, in the number of scales or in a height difference. They come from the circuits \inp{R3}. This matters at \(c=2\), because corrections of relative order \(1/\log N\) are expected.

\begin{table}[t]
\centering\small
\caption{The statements of \cite{PeiT} at \(c=2\). ``Holds'' means that the proof is valid as written, with \(\theta=\pi\).}\label{tab:T}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\toprule
Statement in \cite{PeiT}&At \(c=2\)\\
\midrule
Section 2.1, marks and spins, Lemma 2.1&Holds. The weights in (2.2) are \(1,1,1\), and (2.4) needs \(c>1\) only.\\
(R1)--(R4), Appendix A&Hold. The sources cover each fixed \(c\in[1,2]\). Appendix~A uses positive weights only, and the constants depend on \(c\).\\
(Q), Appendix B&Holds for two or more sets, with both inequalities. No plane limit is used.\\
(P)&Replaced by Section~\ref{ssec:gauss} and Proposition~\ref{prop:variance}. Appendix~D is not needed.\\
(H), Appendix C&Holds, Proposition~\ref{prop:harm}. The plane limit enters in Lemma~C.3 only. Lemma~C.4 uses a compactness argument without a spectral gap.\\
\midrule
Lemmas 3.1, 3.2, 3.4, 3.5, Propositions 3.3, 3.6&Hold. They use (R), reflections and positive weights. The constants depend on the constant in (R3) only.\\
Section 4.1, Lemmas 4.1--4.4, Corollary 4.5, Propositions 4.6, 4.7&Hold. Lemma~4.1 needs \(c\ge1\), Proposition~4.7 needs (Q).\\
Proposition 4.8&Holds along the sequences on which (H) holds.\\
Proposition 5.1&Holds along the sequences on which Propositions \ref{prop:averages} and \ref{prop:harm} hold.\\
\midrule
Proposition 6.1, Lemmas 6.2--6.6&Hold. The blocks are primitive because all weights are positive. The rate \(\ee^{-bM/N}\) comes from (R3).\\
Section 7&Replaced by Section~\ref{sec:bethe} and Appendix~\ref{app:bethe} of this paper. That appendix also proves the parts of Lemmas 7.2 and 7.3 and of (10.8) that are needed.\\
\midrule
Lemmas 8.1--8.3, Proposition 8.4&Hold, with Proposition~\ref{prop:perron}, first along the tori \eqref{eq:special} and then in general.\\
Section 8.4, Theorem 5&Holds. It uses Proposition~6.1 and monotonicity.\\
\midrule
Proposition 9.1&Holds. It uses \(\sigma^2\ne0\) and the parity of the heights.\\
Sections 9.2--9.4, Lemma 9.2, Section 9.5&Hold. The variance of the process on the lines is \(\frac1{2\pi}\) per unit of time. The bound (9.4) follows from Theorem~5 and the eigenvalues.\\
Section 9.6, odd heights&Holds.\\
\midrule
Section 10, the chain&The commuting family is replaced by Lemma~\ref{lem:family} and the energies by Section~\ref{ssec:energies}. The proof of Theorem~6(b), (c) holds, see Section~\ref{ssec:block}.\\
\bottomrule
\end{tabular}
\end{table}

\section{Split edges}\label{sec:split}

\subsection{Proof of Theorem~\ref{thm:split}}\label{ssec:splitproof}

Theorem~\ref{thm:split} is the case \(c=2\) of \cite[Theorems~2 and~3]{PeiS}. The proofs in \cite{PeiS} hold at \(c=2\) with two changes. Lemma~\ref{lem:loops} replaces \cite[Lemma~3.1]{PeiS}, and Lemma~\ref{lem:family} replaces the statement on the chain that is quoted there. Everything that \cite{PeiS} takes from \cite{PeiT} is listed in \cite[Section~2.2]{PeiS} as T1 to T12. By Theorem~\ref{thm:torus} and Table~\ref{tab:T} the items T1 to T11 hold at \(c=2\) with \(\theta=\pi\). Item T12 is Lemma~\ref{lem:family}(c). The proof of \cite[Lemma~5.3]{PeiS} also uses the bound \cite[(9.4)]{PeiT}, which is contained in Table~\ref{tab:T}. In item T9 only the convergence in law of finitely many smooth averages is needed, and this is Proposition~\ref{prop:averages}. Table~\ref{tab:S} lists the steps of the proof. We add some explanations.

\begin{table}[t]
\centering\small
\caption{The steps of \cite{PeiS} at \(c=2\), with \(\theta=\pi\) and \(\alpha=1\).}\label{tab:S}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\toprule
Statement in \cite{PeiS}&At \(c=2\)\\
\midrule
Lemmas 2.1, 2.2, (2.8)&Hold. Lemma 2.1 uses \(\theta>0\) and algebra, Lemma 2.2(b) that every pair of periods has a positive limiting probability.\\
Lemma 3.1&Replaced by Lemma~\ref{lem:loops}, with the constant \(3\) in place of \(5\).\\
Lemma 3.2, (3.1)--(3.3)&Hold. Reflections and nonnegative weights.\\
Proposition 4.1, Lemmas 4.2, 4.3&Hold. The diagonal layers are positive, because the vertex matrix has the eigenvalues \(1,1,3,1\). The good scales are defined with an exponent that does not depend on \(\alpha\).\\
\midrule
Lemmas 5.1--5.4, Propositions 5.5, 5.6&Hold. The process on the lines has the variance \(\frac1{2\pi}\) per unit of time. Double poles at a split edge are excluded by the bound at good scales.\\
Proposition 6.1, Lemma 6.2&Hold. All labels with one energy are treated together, so coincidences are allowed.\\
Lemma 7.1, Corollaries 7.2, 7.3&Hold. Lemma 7.1 needs \(3-\alpha\ge2\), and here \(3-\alpha=2\).\\
\midrule
Lemmas 8.1--8.3, Proposition 8.4&Hold. Circuits, approximate independence and nonnegative weights. The constants do not depend on the shape of the tori.\\
Proof of Theorem 3&Holds, with Lemma~\ref{lem:loops}(a) and (d).\\
Corollary 5, first part&Holds, with Lemma~\ref{lem:family}.\\
\bottomrule
\end{tabular}
\end{table}

\emph{Where \(c<2\) is used in \cite{PeiS}.} The weight \(1-\frac c2\) of the crossing occurs only in \cite[Lemma~3.1]{PeiS}. The other statements of \cite{PeiS} use of loops only that lemma. The grids to which it is applied are the tori with even sides of at least four and the quotient of \(\Z^2\) by the lattice generated by \((2m,2m)\) and \((2l,-2l)\). All of them satisfy the condition of Section~\ref{ssec:pairings}. The moves in \cite[Section~4.1]{PeiS} are single steps between edges with a common vertex, and the two split edges stay far from each other.

\emph{Diagonal layers.} In the basis \({\uparrow\uparrow},{\uparrow\downarrow},{\downarrow\uparrow},{\downarrow\downarrow}\) the matrix of one vertex, read along a diagonal, has the blocks \(1\), \(\bigl(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\bigr)\) and \(1\). It is positive definite.

\emph{The function \(\Phi\).} For a certain integer \(q_0\) let \(\Phi(n)=\zeta_{4q_0n,2n}(S)\) for a source and a sink on two vertical edges in one column at distance \(n\). It is positive by Lemma~\ref{lem:loops}(d). By \cite[Proposition~4.1]{PeiS}, for all \(p\ge2\) and \(B\ge1\) there are \(C,n_0\) and \(\kappa\in(0,1)\) such that for even \(w,h\) with \(B^{-1}\le w/h\le B\) and for \(p\) split edges \(S\) with mutual distances of at least \(d\)
\begin{equation}\label{eq:many}
 \zeta_{w,h}(S)\le C\,\Phi(n)^{p/2}\qquad\text{if }n_0\le n\le\kappa\min(d,w,h).
\end{equation}

\emph{Regularity of \(\Phi\).} In the proof of \cite[Lemma~7.1]{PeiS} let \(G(n)=n^3\Phi(n)\). A scale \(n\) is called good if \(G(m)\le2G(n)\) for \(n_0\le m\le n\), and a record if \(G(m)\le G(n)\) for these \(m\). If \(n\) is a large record, then \(G(n')/G(n)=(1+o(1))(n'/n)^{3-\alpha}\) for \(n\le n'\le2n\). With \(\alpha=1\) this gives \(G(2n)/G(n)\to4>\frac94\). So the maximum of \(G\) on \([n,2n]\) is attained at some \(n_1\ge\frac32n\). This is again a record, and the argument can be repeated. The result is that all large scales are good. A slowly varying factor in \(\Phi\) does no harm here.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:split}}]
(a) is \cite[Theorem~2 and Corollary~7.2]{PeiS} at \(\theta=\pi\). The function \eqref{eq:E} is \cite[(1.9)]{PeiS} with \(\theta=\pi\) and \(\alpha=1\). (c) and (d) are \cite[Theorem~3(b), (c)]{PeiS}. (b) with \(Y=1\) is \cite[Theorem~3(a)]{PeiS}, and for general \(Y\) it is Proposition~\ref{prop:local} below.
\end{proof}

For later use we note from \cite[Lemma~7.1 and (8.7)]{PeiS} that
\begin{equation}\label{eq:Phireg}
 \frac{\Phi(\lfloor\lambda n\rfloor)}{\Phi(n)}\to\frac1\lambda\ \text{ uniformly on compact sets of }\lambda>0,\qquad\frac{\beta(r)}{\Phi(r)}\to b_0\in(0,\infty).
\end{equation}
Theorem~\ref{thm:split}(c) with \(\lambda=2\) gives \(\log_2(\beta(2^{i+1})/\beta(2^i))\to-1\). We sum over \(i\) and use the uniform convergence for \(\lambda\in[1,2]\). So \(\beta(r)=r^{-1+o(1)}\), \(F_N^2=N^{-1+o(1)}\), and for every \(\epsilon>0\) there are \(C\) and \(r_\epsilon\) with
\begin{equation}\label{eq:Potter}
 C^{-1}\Bigl(\frac nr\Bigr)^{1-\epsilon}\le\frac{\beta(r)}{\beta(n)}\le C\Bigl(\frac nr\Bigr)^{1+\epsilon}\qquad(r_\epsilon\le r\le n).
\end{equation}

\subsection{Local functions}\label{ssec:local}

\begin{proposition}\label{prop:local}
Let \(S\) be a finite neutral set of split edges of \(\Z^2\), possibly empty, and let \(Y\) be a function of the arrows at finitely many other edges. Then \(\zeta_{N,M}(S;Y)\) converges as \(N,M\to\infty\) through even numbers in any way.
\end{proposition}

\begin{proof}
By linearity we may assume \(0\le Y\le1\). We compare two tori \(\TT^0\) and \(\TT^1\) with the argument of \cite[Section~8]{PeiS} and use its notation. Choose \(r_0\) such that the edges of \(S\) and of \(Y\) touch only faces in \(Q_{r_0/2}(0)\). Consider pairs of configurations, one on each torus. In system~\(0\) the split edges \(S\) are on \(\TT^0\), and the weight of the pair is multiplied by \(Y\) of the configuration on \(\TT^0\). In system~\(1\) the same is done on \(\TT^1\). So the total weights of the two systems are \(\zeta_{\TT^0}(S;Y)\) and \(\zeta_{\TT^1}(S;Y)\), after division by \(Z_{\TT^0}Z_{\TT^1}\).

The explorations at the scales \(r_i=16^ir_0\), \(i\ge1\), use only heights outside \(Q_{9r_1/8}(0)\). So \(Y\) is a factor of the weight of the innermost part, together with the split edges. In the proof of \cite[Lemma~8.3]{PeiS} this changes only the function \(L_0\), the weight of the pair of innermost parts. The proof uses that \(L_0\ge0\), and it uses no symmetry of \(L_0\). So \cite[(8.4)]{PeiS} holds for the two systems. In the proof of \cite[Proposition~8.4]{PeiS} the weight of the pairs of configurations with few good scales is bounded as before, because \(Y\le1\). With Lemma~\ref{lem:loops}(a) we get
\begin{equation*}
 \bigl|\zeta_{\TT^0}(S;Y)-\zeta_{\TT^1}(S;Y)\bigr|\le2\varrho_B^{J/2}+C\ee^{-aB},
\end{equation*}
where \(\varrho_B<1\) depends only on the threshold \(B\), and the number \(J\) of scales tends to infinity with the sides of the tori, for fixed \(B\) and \(r_0\). Let first the sides of both tori and then \(B\) tend to infinity.
\end{proof}

For \(S=\emptyset\) the limit is \(\Epl Y\), by Lemma~\ref{lem:fk}.

\section{The infinite chain}\label{sec:chain}

\subsection{The limit state}\label{ssec:state}

\begin{proposition}\label{prop:state}
For every local observable \(A\) the numbers \(\langle A\rangle_N\) converge as \(N\to\infty\) through even numbers. The limit \(\langle\cdot\rangle\) is a state that is invariant under translations, under \(g^{\otimes\Z}\) for all \(g\in\mathrm{SU}(2)\), and under time reversal. For distinct sites \(x_i\), signs \(\sigma_i\) and a function \(Y\) of finitely many \(S^z_x\) at other sites
\begin{equation}\label{eq:plane-chain}
 \prod_i(-1)^{x_i}\Bigl\langle\prod_iS^{\sigma_i}_{x_i}\,Y\Bigr\rangle=\zpl(S;Y),
\end{equation}
where \(S\) and \(Y\) are as in Lemma~\textup{\ref{lem:flips}}. In particular \(t(r)=\beta(r)\). The \(S^z_x\) under \(\langle\cdot\rangle\) have the law of half the arrows of one row under \(\Ppl\).
\end{proposition}

\begin{proof}
Every local observable is a linear combination of products of the form \(\prod_iS^{\sigma_i}_{x_i}Y\). If the numbers of the two signs are different, the expectation is zero for all \(N\). Otherwise we use Lemma~\ref{lem:flips}. By Proposition~\ref{prop:local} the correlations \(\zeta_{N,M}(S;Y)\) converge as \(N,M\to\infty\) in any way, so we may let first \(M\) and then \(N\) tend to infinity. This gives the limit and \eqref{eq:plane-chain}. The invariances hold for \(\langle\cdot\rangle_N\) by Lemma~\ref{lem:singlet}. The last statement is the case \(S=\emptyset\).
\end{proof}

The existence of the limit state is not new. Ryan \cite[Theorem~1.1(1)]{Ryan} proved it for a range that contains the isotropic chain, and Kozlowski \cite{Koz} with the Bethe ansatz. As the ground state of a ring is unique, the limits agree.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:two}}]
By \eqref{eq:plane-chain} \(t(r)=\beta(r)\), and this is positive by Theorem~\ref{thm:split}(c). The ratio limit is the one in Theorem~\ref{thm:split}(c), and the exponent is \eqref{eq:Potter}. By rotation invariance \(\langle S^a_0S^a_r\rangle\) does not depend on \(a\). By \eqref{eq:t} and \eqref{eq:plane-chain} \(\langle S^+_0S^-_r\rangle=\langle S^-_0S^+_r\rangle=(-1)^rt(r)\), because a reversal of all arrows exchanges sources and sinks. So
\begin{equation*}
 \langle S^x_0S^x_r\rangle+\langle S^y_0S^y_r\rangle=\tfrac12\langle S^+_0S^-_r+S^-_0S^+_r\rangle=(-1)^rt(r),
\end{equation*}
and each component is \(\frac12(-1)^rt(r)\). The same holds for \(\langle\cdot\rangle_N\) and \(t_N\).
\end{proof}

We have \(t_N(r)>0\) for all even \(N\) and \(0<r<N\), because \(S^+_0S^-_r\) has nonnegative entries and \(v_0>0\). So in the infinite chain and on every ring of even length the correlation of two spins alternates strictly in sign.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:flips}}]
(a) is \eqref{eq:plane-chain} and Theorem~\ref{thm:split}(d) for points \(z_i\) on a horizontal line, with \(t(R)=\beta(R)\).

(b) By \cite[Corollary~5, first part]{PeiS}, whose proof on p.~35 there is valid at \(c=2\) by Table~\ref{tab:S},
\begin{equation}\label{eq:ringF}
 F_N^{-p}\prod_i(-1)^{x_i}\Bigl\langle\prod_iS^{\sigma_i}_{x_i}\Bigr\rangle_N\longrightarrow\prod_{i<j}|2\sin\pi(u_i-u_j)|^{\sigma_i\sigma_j}=\prod_{i<j}(2\pi d(u_i,u_j))^{\sigma_i\sigma_j}.
\end{equation}
The idea is to compare \(v_0\) with a long torus. One applies Theorem~\ref{thm:split}(a) at \(M/N\to\tau\), lets \(\tau\to\infty\) in \eqref{eq:E}, and controls the difference with the spectral gap of order \(1/N\). By Theorem~\ref{thm:split}(c) with \(\rho=1\), \(F_N^2=(2\pi+o(1))\,t(N)\). As \(\sum_{i<j}\sigma_i\sigma_j=\frac12((\sum\sigma_i)^2-p)=-\frac p2\), the powers of \(2\pi\) cancel, and \eqref{eq:flipsring} follows.
\end{proof}

\subsection{The magnetization of a block}\label{ssec:block}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:energy}(b), (c)}]
By rotation invariance we may take \(a=z\). By Proposition~\ref{prop:state} the variables \(S^z_j\) are half the arrows in one row under \(\Ppl\). Let \(f_0,f_1,\dots\) be the consecutive faces of a row such that the arrow number \(j\) lies between \(f_{j-1}\) and \(f_j\). Up to one common sign \(S^z_j=\frac12(h(f_j)-h(f_{j-1}))\). So with \(\VV(u)=\Epl[(h(x+u)-h(x))^2]\), \(u\in\Z^2\), and the unit vector \(\eb_1\)
\begin{equation*}
 \langle\Sigma_n^2\rangle=\tfrac14\VV(n\eb_1).
\end{equation*}
By \eqref{eq:fullplane} with \(n=2\) we know the limits of the mean products of two increments with separate end points, with the constant \(\frac2\pi\). They determine the variance of one increment up to \(o(\log)\) by the parallelogram identity
\begin{equation*}
 2\,\Epl\bigl[(h(x_1)-h(y_1))(h(x_2)-h(y_2))\bigr]=\VV(x_1-y_2)+\VV(y_1-x_2)-\VV(x_1-x_2)-\VV(y_1-y_2).
\end{equation*}
Take \(x_1=w+w'\), \(y_1=w\), \(x_2=w'\), \(y_2=0\) with \(w,w'\in\Z^2\) of order \(R\), and put \(\mathsf W(u)=\VV(u)-\frac2{\pi^2}\log(|u|/R)\). Then \(\mathsf W(w+w')+\mathsf W(w-w')-2\mathsf W(w)\to0\) if \(w/R\) and \(w'/R\) stay in a compact set on which \(w\ne\pm w'\) and \(w,w'\ne0\). The first two terms are symmetric in \(w\) and \(w'\), so \(\mathsf W(w)-\mathsf W(w')\to0\). If \(w\) is close to \(\pm w'\), we compare both with a third vector. Hence
\begin{equation}\label{eq:Vratio}
 \VV(w)-\VV(w')-\frac2{\pi^2}\log\frac{|w|}{|w'|}\longrightarrow0,
\end{equation}
uniformly if \(|w|/R\) and \(|w'|/R\) stay in a compact subset of \((0,\infty)\). With \(w=n'\eb_1\) and \(w'=n\eb_1\) this is the second statement in \eqref{eq:block}. We sum over the scales \(2^i\). So \(\VV(w)=(\frac2{\pi^2}+o(1))\log|w|\), and this is the first statement.

(c) The proof is that of \cite[Theorem~6(c)]{PeiT}. A summation by parts writes \(\sum_jg(j/R)S^z_j\) as the integral of \(h(Rx)\) against a signed measure \(\mu_R\) on a line. It has integral zero and converges weakly to \(\mu=-\frac12g'(x_1)\,\dd x_1\). Let \(\mu^\epsilon\) be a smooth average of \(\mu\) at the scale \(\epsilon\). For \(\mu^\epsilon\) Proposition~\ref{prop:averages} gives a Gaussian limit with variance \(-\frac1{\pi^2}\iint\log|x-y|\,\mu^\epsilon(\dd x)\mu^\epsilon(\dd y)\). By \eqref{eq:Vratio} and the bound that follows from it by summation over scales, the second moment of the difference converges to the same expression with \(\mu-\mu^\epsilon\). This tends to zero as \(\epsilon\to0\), because the potential of \(\mu\) is continuous. So the limit is Gaussian, with variance
\begin{equation*}
 -\frac1{4\pi^2}\iint g'(x)g'(y)\log|x-y|\,\dd x\,\dd y=\frac1{8\pi^2}\iint\frac{(g(x)-g(y))^2}{(x-y)^2}\,\dd x\,\dd y .\qedhere
\end{equation*}
\end{proof}

Theorem~\ref{thm:energy}(c) says nothing about the correlation \(\langle S^z_0S^z_r\rangle\) at one distance. By Theorem~\ref{thm:two} it is \((-1)^r\frac12t(r)\), which is much larger than the smooth part of order \(r^{-2}\) that is seen in (b) and (c). In sums against smooth functions the alternating part cancels.

\section{Directions}\label{sec:directions}

In this section we deduce Theorem~\ref{thm:directions} from Theorem~\ref{thm:flips} and the rotation invariance. The correlations \(\langle\prod_i\ab_i\cdot\Sb_{x_i}\rangle\) are linear in each \(\ab_i\), and we extend them to \(\ab_i\in\C^3\) by linearity. Let \(\eb_x,\eb_y,\eb_z\) be the unit vectors and \(\eb_\pm=\eb_x\pm\ii\eb_y\), so \(\eb_\pm\cdot\Sb=S^\pm\).

\subsection{An odd number of spins}\label{ssec:oddp}

\begin{lemma}\label{lem:odd}
If \(p\) is odd and the sites \(x_i\) are distinct, then \(\langle\prod_i\ab_i\cdot\Sb_{x_i}\rangle=\langle\prod_i\ab_i\cdot\Sb_{x_i}\rangle_N=0\).
\end{lemma}

\begin{proof}
By linearity let the \(\ab_i\) be real. Then the product \(A\) is self-adjoint and its expectation is real. Time reversal \(\Theta\) is antiunitary, \(\Theta S^a\Theta^{-1}=-S^a\), and the expectation of \(\Theta A\Theta^{-1}\) is the complex conjugate of that of \(A\). So \(\langle A\rangle=(-1)^p\langle A\rangle=-\langle A\rangle\).
\end{proof}

\subsection{Coplanar directions}\label{ssec:coplanar}

\begin{lemma}\label{lem:cauchy}
Let \(p\) be even, \(z_1<\dots<z_p\) real, and \(D_{ij}=z_j-z_i\) for \(i<j\). Let \(\nn_1,\nn_2\in\R^3\) be orthonormal and \(\ab_i=w_i\nn_1+w_i'\nn_2\) with \(w_i,w_i'\in\C\). Then
\begin{equation}\label{eq:cauchy}
 2^{-p/2}\,\Pf\Bigl[\frac{\ab_i\cdot\ab_j}{D_{ij}}\Bigr]=2^{-p}\sum_{\sigma:\,\sum\sigma_i=0}\ \prod_{\sigma_i=+}(w_i-\ii w_i')\prod_{\sigma_i=-}(w_i+\ii w_i')\prod_{i<j}D_{ij}^{\sigma_i\sigma_j}.
\end{equation}
The same holds for \(0\le u_1<\dots<u_p<1\) and \(D_{ij}=\frac1\pi\sin\pi(u_j-u_i)\).
\end{lemma}

\begin{proof}
Both sides are linear in each \(\ab_i\). So it suffices to take \(\ab_i=\nn_1+\ii\sigma_i\nn_2\) for each choice of signs \(\sigma\). For this vector \(w_i-\ii w_i'\) is \(2\) if \(\sigma_i=+\) and \(0\) if \(\sigma_i=-\), and \(w_i+\ii w_i'\) is \(0\) and \(2\). So the right side is \(\prod_{i<j}D_{ij}^{\sigma_i\sigma_j}\) if \(\sum\sigma_i=0\), and \(0\) otherwise. On the left \(\ab_i\cdot\ab_j\) is \(0\) if \(\sigma_i=\sigma_j\), and \(2\) otherwise. If \(\sum\sigma_i\ne0\), every pairing contains a pair with equal signs, and the left side is \(0\).

Let \(\sum\sigma_i=0\). Up to a sign the Pfaffian is the determinant of the matrix with the entries \(\pm2/D_{ij}\), where \(i\) runs over the indices with \(\sigma_i=+\), \(j\) over those with \(\sigma_j=-\), and the sign is \(-\) if \(j<i\). For \(D_{ij}=z_j-z_i\) this is a Cauchy matrix, and Cauchy's determinant gives the absolute value \(2^{p/2}\prod_{i<j}D_{ij}^{\sigma_i\sigma_j}\). For the sines put \(q_i=\ee^{2\pi\ii u_i}\). Then \(\frac1{\sin\pi(u_j-u_i)}=\frac{2\ii(q_iq_j)^{1/2}}{q_j-q_i}\), and the additional factors cancel in Cauchy's formula.

It remains to show that the Pfaffian is positive. By the formula for the absolute value it has no zero on the connected set of ordered points, so its sign is constant there. We use induction on \(p\). For \(p=2\) it is \(2/D_{12}>0\). For \(p>2\) there is \(i\) with \(\sigma_i\ne\sigma_{i+1}\). Let \(D_{i,i+1}\to0\) while the other points are fixed. In \eqref{eq:Pf} the pairings that contain \(\{i,i+1\}\) give \(2/D_{i,i+1}\) times the Pfaffian of the other \(p-2\) points, because a chord between neighbours crosses no other chord. The other terms stay bounded. So the sign is that for \(p-2\) points.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:directions}(a)}]
For odd \(p\) this is Lemma~\ref{lem:odd}. Let \(p\) be even, and let all \(\ab_i\) lie in the span of the orthonormal vectors \(\nn_1,\nn_2\). By Proposition~\ref{prop:state} we may take \(\nn_1=\eb_x\) and \(\nn_2=\eb_y\). Then
\begin{equation*}
 \ab_i\cdot\Sb=\tfrac12(w_i-\ii w_i')\,S^++\tfrac12(w_i+\ii w_i')\,S^- .
\end{equation*}
We expand the product. The terms with \(\sum\sigma_i\ne0\) vanish, and for the others we use Theorem~\ref{thm:flips}(a). The limit is the right side of \eqref{eq:cauchy}.
\end{proof}

\subsection{Four spins}\label{ssec:four}

\begin{lemma}\label{lem:four}
Let \(\mathsf Q\) be a \(4\)-linear form on \(\C^3\) that is invariant under rotations. Then there are unique numbers \(\mathsf a,\mathsf b,\mathsf c\) with
\begin{equation*}
 \mathsf Q(\ab_1,\dots,\ab_4)=\mathsf a\,(\ab_1\cdot\ab_2)(\ab_3\cdot\ab_4)+\mathsf b\,(\ab_1\cdot\ab_3)(\ab_2\cdot\ab_4)+\mathsf c\,(\ab_1\cdot\ab_4)(\ab_2\cdot\ab_3).
\end{equation*}
With \(\mathsf Q_{++--}=\mathsf Q(\eb_+,\eb_+,\eb_-,\eb_-)\) and so on,
\begin{align*}
 8\mathsf a&=\mathsf Q_{+-+-}+\mathsf Q_{+--+}-\mathsf Q_{++--},\\
 8\mathsf b&=\mathsf Q_{++--}+\mathsf Q_{+--+}-\mathsf Q_{+-+-},\\
 8\mathsf c&=\mathsf Q_{++--}+\mathsf Q_{+-+-}-\mathsf Q_{+--+}.
\end{align*}
\end{lemma}

\begin{proof}
By the first fundamental theorem of invariant theory for \(\mathrm{SO}(3)\) the invariant multilinear forms are spanned by products of scalar products \(\ab_i\cdot\ab_j\) and determinants \(\det(\ab_i,\ab_j,\ab_k)\) in which every vector occurs once. With four vectors a determinant would leave one vector alone. So \(\mathsf Q\) is a combination of the three products above. As \(\eb_\pm\cdot\eb_\pm=0\) and \(\eb_+\cdot\eb_-=2\), we have \(\mathsf Q_{++--}=4(\mathsf b+\mathsf c)\), \(\mathsf Q_{+-+-}=4(\mathsf a+\mathsf c)\) and \(\mathsf Q_{+--+}=4(\mathsf a+\mathsf b)\). These equations have the stated solution.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:directions}(b), (c)}]
By Proposition~\ref{prop:state} the left side of \eqref{eq:four} is an invariant form \(\mathsf Q^R\) as in Lemma~\ref{lem:four}. By Theorem~\ref{thm:flips}(a) its values at \(\eb_\pm\) converge. Put
\begin{equation*}
 A=z_{12}\,z_{34},\qquad B=z_{13}\,z_{24},\qquad C=z_{14}\,z_{23}.
\end{equation*}
Then \(\mathsf Q^R_{++--}\to\frac A{BC}\), \(\mathsf Q^R_{+-+-}\to\frac B{AC}\) and \(\mathsf Q^R_{+--+}\to\frac C{AB}\). So the coefficients converge,
\begin{equation*}
 \mathsf a\to\frac{B^2+C^2-A^2}{8ABC},\qquad\mathsf b\to\frac{A^2+C^2-B^2}{8ABC},\qquad\mathsf c\to\frac{A^2+B^2-C^2}{8ABC}.
\end{equation*}
For \(z_1<z_2<z_3<z_4\) we have \(B=A+C\). So \(B^2+C^2-A^2=2BC\), \(A^2+C^2-B^2=-2AC\) and \(A^2+B^2-C^2=2AB\), and the limits are \(\frac1{4A}\), \(-\frac1{4B}\) and \(\frac1{4C}\). This is (b).

(c) The proofs are the same with \(\langle\cdot\rangle_N\), which is invariant by Lemma~\ref{lem:singlet}, with Theorem~\ref{thm:flips}(b) and with the second case of Lemma~\ref{lem:cauchy}. For four points on a circle in cyclic order the chords also satisfy \(B=A+C\), by Ptolemy's theorem.
\end{proof}

If the pairs \(\{x_1,x_2\}\) and \(\{x_3,x_4\}\) are far from each other, then \(B\) and \(C\) are large compared with \(A\), and the limit in \eqref{eq:four} is close to the product of the limits \(\frac12\ab_1\cdot\ab_2/z_{12}\) and \(\frac12\ab_3\cdot\ab_4/z_{34}\) of the two pairs. In field theory the staggered magnetization corresponds to the field \(\operatorname{tr}(g\sigb)\) of the \(\mathrm{SU}(2)\) Wess--Zumino--Witten model at level one \cite{Aff86,AH}, and the four-point function of \(g\) goes back to Knizhnik and Zamolodchikov \cite{KZ}. We did not find \eqref{eq:four} or \eqref{eq:coplanar} stated for the chain, but the structure is standard there.

\subsection{Six and more spins}\label{ssec:six}

For \(p\ge6\) the coplanar limits do not determine the limits for arbitrary directions. The form
\begin{equation}\label{eq:six}
 \det(\ab_1,\ab_2,\ab_3)\,\det(\ab_4,\ab_5,\ab_6)
\end{equation}
is invariant under rotations and is not zero, but it vanishes if all \(\ab_i\) lie in one two-dimensional subspace. By Lemma~\ref{lem:four} there is no such form in four vectors. So for six spins in general directions further information is needed. For example, it would suffice to know, for all orders of the sites, the limits of the correlations of four spin flips and two factors \(S^z\) at macroscopic distances. In the six-vertex model these are correlations of four split edges and two arrows. Our methods give the arrows near split edges only after an average over a macroscopic region, and the alternating part of an arrow disappears in such an average. The free field predicts that \eqref{eq:coplanar} holds for all directions and all even \(p\). We do not prove this.

\section{The staggered magnetization}\label{sec:moments}

The sum of \(t(r)\) over \(r\le n\) is not determined by its values at distances of order \(n\), because \(t\) is regularly varying with index \(-1\). So for Theorem~\ref{thm:moment} we have to compare the ring with the infinite chain at all distances. Recall \(U=T/\Lambda_0\) and the function \(\Phi\) of Section~\ref{ssec:splitproof}. By Lemma~\ref{lem:singlet} \(\|U\|\le1\) for all even \(N\).

\begin{proposition}\label{prop:ringchain}
\begin{enumerate}
\item[(a)] There is \(C\) with \(t_N(r)\le C\,t(r)\) for all even \(N\ge4\) and \(1\le r\le\frac N2\).
\item[(b)] If \(N\to\infty\), \(r_N\ge1\) and \(r_N/N\to0\), then \(t_N(r_N)/t(r_N)\to1\).
\end{enumerate}
\end{proposition}

\begin{proof}
Let \(\cO=S^+_0S^-_r\), and let \(S\) be the pair of split edges in the columns \(0\) and \(r\) of one row. For a strip of the torus with the matrix \(X\), divided by \(\Lambda_0\) for each row, that has \(2l\) rows and contains split edges \(S''\), the reflection in the ends of the strip gives \cite[(3.3)]{PeiS}
\begin{equation}\label{eq:HS}
 \|X\|_\HS^2=\Tr U^{4l}\ \zeta_{N,4l}(S''\cup\vartheta S''),
\end{equation}
where \(\vartheta S''\) is the reflected set with reversed charges. By Theorem~\ref{thm:torus}(a) and (c), \(\Tr U^M\) is bounded if \(M/N\) stays in a compact subset of \((0,\infty)\) and \(N\) is large.

(a) By \eqref{eq:Phireg} for each fixed \(\kappa>0\) there are \(C\) and \(r_1\) with \(\Phi(\lfloor\kappa r\rfloor)\le C\,t(r)\) for \(r\ge r_1\). Let \(r_1\le r\le\frac N2\) and let \(N\) be large. Put \(l=\frac N2\) and \(X=U^l\cO U^l\). As \(Uv_0=v_0\) and \(\GG\) only changes signs,
\begin{equation*}
 t_N(r)=\langle v_0,\cO v_0\rangle=\langle v_0,Xv_0\rangle\le\|X\|_\HS .
\end{equation*}
In \eqref{eq:HS} there are four split edges on \(\TT_{N,2N}\). The reflected pair is at the vertical distance \(N\) from \(S\), so all mutual distances are at least \(r\). By \eqref{eq:many} with \(p=4\) and \(B=2\) we get \(\|X\|_\HS^2\le C\,\Phi(\lfloor\kappa r\rfloor)^2\le C\,t(r)^2\). For the finitely many remaining \(N\), and for \(r<r_1\), we use \(t_N(r)\le1\) and \(t(r)>0\).

(b) If \(r_N\) stays bounded along a subsequence, the claim along it follows from Proposition~\ref{prop:state}. So let \(r=r_N\to\infty\). We use the comparison of two tori in \cite[Proposition~8.4]{PeiS} for \(\TT^0=\TT_{N,M}\) with \(M\ge N\) and \(\TT^1=\TT_{N',N'}\) with \(N'\ge N\), all sides even. Let \(r_0=2r+C\), \(r_i=16^ir_0\), and let \(J\) be the largest integer such that the box \(Q_{8r_J}(0)\) has a side of at most \(s_0N\). Here \(s_0\) is the constant in the definition of small boxes in \cite{PeiT}, and we may take \(s_0\le\frac1{10}\). So \(J\ge\log_{16}(N/r)-C\) for all these \(M\) and \(N'\), and \(J\to\infty\). Then \cite[(8.5)]{PeiS} says
\begin{equation}\label{eq:twotori}
 |\zeta_{\TT^0}(S)-\zeta_{\TT^1}(S)|\le\varrho_B^{J/2}\bigl(\zeta_{\TT^0}(S)+\zeta_{\TT^1}(S)\bigr)+C\ee^{-aB}\mathfrak m,\qquad\mathfrak m=\max_{i,\vartheta}\,\zeta_{\TT^i}(S\cup\vartheta S)^{1/2},
\end{equation}
for each threshold \(B\) and large \(r\), with \(\varrho_B<1\). Here \(\vartheta\) runs over the reflections in horizontal and vertical lines at a distance between \(r_0\) and \(8r_J\) from \(0\). We also have \(\zeta_{\TT^i}(S)\le\mathfrak m\). We claim that
\begin{equation}\label{eq:mbound}
 \mathfrak m\le C\,t(r)\qquad\text{with }C\text{ independent of }M,N,N'\text{ and }B.
\end{equation}
Given this, the left side of \eqref{eq:twotori} is at most \(C(\varrho_B^{J/2}+\ee^{-aB})\,t(r)\). Let \(M\to\infty\) and \(N'\to\infty\) at fixed \(N\). By Lemma~\ref{lem:flips} and Theorem~\ref{thm:split}(b) the left side tends to \(|t_N(r)-t(r)|\). Now let first \(N\to\infty\) and then \(B\to\infty\).

\emph{Proof of \eqref{eq:mbound}.} Let \(S'=S\cup\vartheta S\). The four split edges have mutual distances of at least \(r\). As \(16r_J\le\frac N{10}\) and \(r\le r_J/32\), they lie in \(Q_{N/8}(0)\). On \(\TT_{N',N'}\), and on \(\TT_{N,M}\) with \(M\le4N\), \eqref{eq:many} with \(p=4\) and \(B=4\) gives \(\zeta(S')\le C\,\Phi(\lfloor\kappa r\rfloor)^2\le C\,t(r)^2\). Let \(M>4N\). Let \(X\) be the matrix of the strip of \(2N\) rows with \(S'\) in its middle, divided by \(\Lambda_0\) for each row. The distance of \(S'\) from the ends of the strip is at least \(\frac N2\). Then
\begin{equation*}
 \Tr U^M\ \zeta_{N,M}(S')=\Tr(X\,U^{M-2N})\le\|X\|_\HS\,\|U^{M-2N}\|_\HS .
\end{equation*}
As \(M\) is even, \(\Tr U^M\ge1\). As \(\|U\|\le1\) and \(2M-4N\ge4N\), \(\|U^{M-2N}\|_\HS^2=\Tr U^{2M-4N}\le\Tr U^{4N}\le C\). By \eqref{eq:HS} \(\|X\|_\HS^2=\Tr U^{4N}\,\zeta_{N,4N}(S'\cup\vartheta'S')\) with eight split edges at mutual distances of at least \(r\), and by \eqref{eq:many} with \(p=8\) this is at most \(C\,\Phi(\lfloor\kappa r\rfloor)^4\). So again \(\zeta_{N,M}(S')\le C\,\Phi(\lfloor\kappa r\rfloor)^2\le C\,t(r)^2\).
\end{proof}

\begin{lemma}\label{lem:slow}
\(L(n)\) is slowly varying and \(n\,t(n)/L(n)\to0\). For every \(\varepsilon\in(0,1)\), \((L(n)-L(\lfloor\varepsilon n\rfloor))/L(n)\to0\). In particular \(L(n)=n^{o(1)}\).
\end{lemma}

\begin{proof}
Let \(\varepsilon\in(0,1)\), and let \(q\ge1\) be an integer. By \eqref{eq:ratio} \(t(r)=(1+o(1))\,n\,t(n)/r\), uniformly for \(\varepsilon^qn\le r\le n\). So each of the \(q\) sums of \(t(r)\) over \(\varepsilon^{j+1}n<r\le\varepsilon^jn\), \(0\le j<q\), is \((\log\frac1\varepsilon+o(1))\,n\,t(n)\). Their sum is at most \(L(n)\). Hence \(L(n)\ge(q+o(1))(L(n)-L(\lfloor\varepsilon n\rfloor))\) and \(L(n)\ge(q\log\frac1\varepsilon+o(1))\,n\,t(n)\). As \(q\) is arbitrary, the second and the third claim follow. As \(L\) is monotone, \(L(\lfloor\lambda n\rfloor)/L(n)\to1\) for every \(\lambda>0\). Since \(L(2^{i+1})/L(2^i)\to1\) and \(L\ge\frac14\), \(L(n)=n^{o(1)}\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:moment}}]
The statements on \(L\) are Lemma~\ref{lem:slow}. For the ring we use \(\Sb_i\cdot\Sb_i=\frac34\), translation invariance, \((-1)^r\langle\Sb_0\cdot\Sb_r\rangle_N=\frac32t_N(r)\) and \(t_N(N-r)=t_N(r)\). So
\begin{equation*}
 \langle\Mb_N\cdot\Mb_N\rangle_N=N\Bigl\{\frac34+\frac32\sum_{r=1}^{N-1}t_N(r)\Bigr\}=3N\Bigl\{\frac14+\sum_{1\le r<N/2}t_N(r)+\frac12t_N\Bigl(\frac N2\Bigr)\Bigr\}.
\end{equation*}
For \(\varepsilon\in(0,\frac12)\) let \(\eta(\varepsilon,N)=\max_{1\le r\le\varepsilon N}|t_N(r)/t(r)-1|\). By Proposition~\ref{prop:ringchain}(b) the limit superior of \(\eta(\varepsilon,N)\) as \(N\to\infty\) tends to zero as \(\varepsilon\to0\), since otherwise there would be a sequence that contradicts it. By Proposition~\ref{prop:ringchain}(a) the sum of \(t_N(r)\) over \(\varepsilon N<r\le\frac N2\) is at most \(C(L(N)-L(\lfloor\varepsilon N\rfloor))\). So the last bracket differs from \(L(N)\) by at most
\begin{equation*}
 \eta(\varepsilon,N)\,L(N)+C\bigl(L(N)-L(\lfloor\varepsilon N\rfloor)\bigr).
\end{equation*}
We divide by \(L(N)\) and let \(N\to\infty\), with Lemma~\ref{lem:slow}, and then \(\varepsilon\to0\). This gives the first formula in \eqref{eq:moment}. For the infinite chain
\begin{equation*}
 \Bigl\langle\Bigl(\sum_{j=1}^n(-1)^j\Sb_j\Bigr)^2\Bigr\rangle=\frac34n+3\sum_{r=1}^{n-1}(n-r)\,t(r)=3\sum_{m=0}^{n-1}L(m).
\end{equation*}
As \(L\) is monotone, this is at most \(3nL(n)\) and at least \(3(1-\varepsilon)n\,L(\lfloor\varepsilon n\rfloor)-C\). By Lemma~\ref{lem:slow} it is \((3+o(1))\,nL(n)\).
\end{proof}

In particular \(\langle\Mb_N\cdot\Mb_N\rangle_N/N^2=N^{-1+o(1)}\), so there is no long-range order in the ring. The distances of order \(N\) contribute only \(O(N^2t(N))=o(NL(N))\) to the second moment.

\section{Staggered arrows and pairs of edges on one loop}\label{sec:stag}

\begin{lemma}\label{lem:coherent}
Let the grid be \(\Z^2\), or \(\TT_{N,M}\) with even \(N,M\). For every pairing the reference directions of the edges orient each loop coherently.
\end{lemma}

\begin{proof}
The colours of the four faces at a vertex alternate. Suppose that the north-east face is black. The reference direction has the black face on its left. So the edges to the north and to the south are directed towards the vertex, and the edges to the east and to the west away from it. If the north-east face is white, all four directions are reversed. In both cases each of the two turns pairs an incoming with an outgoing edge.
\end{proof}

This uses that there are no crossings, so it is special to \(c=2\).

\begin{proof}[Proof of Theorem~\textup{\ref{thm:loops}}]
(a) First consider the torus. For a pairing \(\varpi\) let \(n_\ell\) be the number of the edges \(e_1,\dots,e_p\) on the loop \(\ell\). By Lemma~\ref{lem:coherent} and \eqref{eq:fair} \(\hs_e\) has the same value on all edges of a loop, and these values are independent fair signs. So
\begin{equation}\label{eq:even}
 \EE\prod_i\hs_{e_i}=\Pl(n_\ell\text{ is even for all }\ell).
\end{equation}
On the other side we sum \eqref{eq:ZS} over the \(2^p\) choices of charges at \(e_1,\dots,e_p\). A loop with \(n_\ell=0\) gives the factor \(2\). A loop with odd \(n_\ell\) has no alternating charges. A loop with even \(n_\ell\ge2\) has two choices of alternating charges with the factor \(1\) each, together \(2\). So the sum of \(Z(S)\) over the charges is \(\sum_\varpi2^{\#\text{loops}(\varpi)}\one\{n_\ell\text{ is even for all }\ell\}\), and this is \(Z\) times the right side of \eqref{eq:even}.

As \(N,M\to\infty\) the left side of \eqref{eq:stag} converges to the corresponding expectation in the plane by Lemma~\ref{lem:fk}, and the right side converges by Theorem~\ref{thm:split}(b). In the limit formula the sets that are not neutral have correlation zero, and for the neutral ones we use Theorem~\ref{thm:split}(d).

(b) By Lemma~\ref{lem:fk} the arrows in the plane are fair orientations of the loops under \(\phi\). So as in \eqref{eq:even}
\begin{equation}\label{eq:evenpl}
 \Epl\prod_i\hs_{e_i}=\phi(\text{every loop contains an even number of the edges }e_1,\dots,e_p).
\end{equation}
For \(p=2\) this is \(\phi(e\sim f)\). The two neutral choices of charges on the right side of \eqref{eq:stag} have the same correlation, by a reversal of all arrows. So \(\phi(e\sim f)=2\zpl(S)\). Now use Theorem~\ref{thm:split}(c) and (d) with \(p=2\).
\end{proof}

For two vertical edges in one row at distance \(r\) we have \(\phi(e\sim f)=2\beta(r)=2t(r)\) exactly. So the staggered correlation of two spins of the chain is a probability for the loops of the critical random-cluster model on a square lattice,
\begin{equation*}
 (-1)^r\langle\Sb_0\cdot\Sb_r\rangle=\tfrac34\,\phi(e\sim f).
\end{equation*}
By \eqref{eq:evenpl} and Theorem~\ref{thm:loops}(a) the probability that every loop contains an even number of the edges \(e_1,\dots,e_p\), divided by \(\beta(R)^{p/2}\), tends to \(\sum_\sigma\prod_{i<j}|z_i-z_j|^{\sigma_i\sigma_j}\).

\begin{corollary}\label{cor:number}
Let \(e\) be an edge of \(\Z^2\). As \(n\to\infty\), the expected number under \(\phi\) of the edges \(f\ne e\) at Euclidean distance at most \(n\) from \(e\) that lie on the loop of \(e\) is \((8\pi+o(1))\,n^2\beta(n)\).
\end{corollary}

\begin{proof}
This number is the sum of \(2\zpl(S)\) over \(f\), with a source at \(e\) and a sink at \(f\). Fix \(\epsilon>0\). For \(\epsilon n\le|f-e|\le n\) Theorem~\ref{thm:split}(c) and (d) give \(\zpl(S)=(1+o(1))\,\beta(n)\,n/|f-e|\), uniformly by compactness. There are two edges per unit of area. So this part is \(4\beta(n)\,(2\pi(1-\epsilon)+o(1))\,n^2\). For \(r_1\le|f-e|<\epsilon n\) with a large constant \(r_1\) we have \(\zpl(S)\le C\beta(\lfloor|f-e|\rfloor)\le C(n/|f-e|)^{3/2}\beta(n)\) by \eqref{eq:Potter}, and this part is at most \(C\epsilon^{1/2}n^2\beta(n)\). The part with \(|f-e|<r_1\) is bounded, and \(n^2\beta(n)\to\infty\). Let first \(n\to\infty\) and then \(\epsilon\to0\).
\end{proof}

\appendix

\section{The Bethe equations at fixed \texorpdfstring{\(N\)}{N}}\label{app:bethe}

In this appendix \(N\) is even, \(1\le n\le\frac N2\) and \(k=\frac N2-n\). We prove the statements on Bethe roots that are used in the proof of Lemma~\ref{lem:roots}. They are \cite[Lemmas~7.2 and~7.3 and (10.8)]{PeiT}, written in variables that have a limit at \(\Delta=-1\).

For \(0<\zeta\le\frac\pi2\) let \(p_\zeta\), \(v_\zeta\) and \(F_\zeta\) be as in \eqref{eq:Fzeta}, and for real \(|x|<1\) let
\begin{equation*}
 a_\zeta(x)=\frac{\sin((1+x)\zeta/2)}{\sin(\zeta/2)},\qquad b_\zeta(x)=a_\zeta(-x),\qquad c=2\cos\tfrac\zeta2 .
\end{equation*}
As \(\zeta\to0\) these weights tend to \eqref{eq:family}. The value \(\Delta=-\cos\zeta\) does not depend on \(x\). Let \(\Lambda_\zeta(x)\) be the largest eigenvalue, on the block with \(n\) up arrows, of the row matrix with these weights. The block is primitive, so this eigenvalue is simple and real analytic in \((x,\zeta)\).

\begin{lemma}\label{lem:BAE}
Let \(0<\zeta\le\frac\pi2\). There are real \(u_1<\dots<u_n\) with \(u_{n+1-j}=-u_j\) and \(F_\zeta(u_j)=j-\frac{n+1}2\) for \(1\le j\le n\), such that the function \(Q(x)=\prod_{j=1}^n\sin(\zeta(\frac x2-\ii u_j))\) satisfies for all real \(|x|<1\)
\begin{equation}\label{eq:TQ}
 \Lambda_\zeta(x)\,Q(x)=(-1)^n\bigl\{a_\zeta(x)^N\,Q(x-2)+b_\zeta(x)^N\,Q(x+2)\bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1. The angle \(\zeta=\frac\pi2\).} Here \(v_\zeta=0\), and the equations are \(p_\zeta(u_j)=2\pi I_j/N\) with \(I_j=j-\frac{n+1}2\). They have a real solution, because \(|2\pi I_j/N|<\frac\pi2=p_\zeta(+\infty)\). The derivative of the system in \((u_j)\) is diagonal with positive entries. By the implicit function theorem there is an analytic solution for \(\zeta\) near \(\frac\pi2\). It is ordered, and by uniqueness it is symmetric. We use the coordinate Bethe ansatz in the form \cite[(10)--(14), pp.~7--8, and Appendix~A.1]{DKKMT}, with the parameters \(\theta=\frac\pi2(1-x)\), \(r=1\) and \(\lambda_j=\zeta u_j\) there. It is stated for \(a\ge b\), that is \(x\ge0\). It extends to \(|x|<1\), because after multiplication by \(Q(x)\) both sides of the eigenvalue equation are analytic in \(x\). It gives the following. Let \(y_1<\dots<y_n\) be the positions of the up arrows in \(\{1,\dots,N\}\). The vector
\begin{equation*}
 \psi(y_1,\dots,y_n)=\sum_{\pi\in\mathfrak S_n}\sgn(\pi)\prod_j\ee^{\ii p_\zeta(u_{\pi(j)})y_j}\prod_{j<l}\sinh\bigl(\ii\zeta+\zeta(u_{\pi(l)}-u_{\pi(j)})\bigr)
\end{equation*}
satisfies the eigenvalue equation of the row matrix with the weights \(a_\zeta(x),b_\zeta(x),c\), and the factor in this equation is the right side of \eqref{eq:TQ} divided by \(Q(x)\), if \(Q(x)\ne0\). At \(\zeta=\frac\pi2\) the last product does not depend on \(\pi\). So \(\psi\) is a nonzero multiple of
\begin{equation*}
 \det\bigl(\ee^{2\pi\ii I_ly_j/N}\bigr)_{j,l}=\prod_{j<l}2\ii\sin\frac{\pi(y_l-y_j)}N .
\end{equation*}
All coordinates are nonzero and have the same phase. For \(\zeta\) near \(\frac\pi2\) the vector \(\psi\) is close to this one. So its scalar product with the positive left eigenvector for \(\Lambda_\zeta(x)\) is not zero, and the factor is \(\Lambda_\zeta(x)\). This proves \eqref{eq:TQ} for \(\zeta\) in an interval \((\frac\pi2-\varepsilon_0,\frac\pi2]\) and all \(|x|<1\) with \(Q(x)\ne0\), where \(\varepsilon_0\) does not depend on \(x\), because \(\psi\) does not. By continuity it holds for all \(|x|<1\).

\emph{Step 2. An analytic family of solutions.} Let \(\cP\) be the space spanned by the functions \(\ee^{\ii\zeta(j-n/2)x}\), \(0\le j\le n\), with the coefficients as coordinates. For each \(|x|<1\) \eqref{eq:TQ} is one linear equation for \(Q\in\cP\), and its coefficients are analytic in \(\zeta\). We call these equations the rows. For \(\zeta\) near \(\frac\pi2\) they have a common nonzero solution. So all determinants of \(n+1\) rows vanish near \(\frac\pi2\), hence for all \(\zeta\).

If \(\zeta/\pi\) is irrational, the space of common solutions has dimension one. To see this, let \(Q_1,Q_2\) be solutions and put \(\mathsf w(x)=Q_1(x)Q_2(x+2)-Q_2(x)Q_1(x+2)\). Eliminating \(\Lambda_\zeta\) gives \(b_\zeta(x)^N\mathsf w(x)=a_\zeta(x)^N\mathsf w(x-2)\), first for \(|x|<1\) and then for all complex \(x\). As \(a_\zeta(-1)=0\) and \(b_\zeta(-1)\ne0\), \(\mathsf w\) has a zero of order at least \(N\) at \(x=-1\). The two extreme frequencies cancel in \(\mathsf w\). So \(\ee^{\ii\zeta(n-1)x}\mathsf w(x)\) is a polynomial in \(\ee^{\ii\zeta x}\) of degree at most \(2n-2<N\), and therefore \(\mathsf w=0\). Hence \(Q_1/Q_2\) has the period \(2\). It also has the period \(2\pi/\zeta\). As \(\zeta/\pi\) is irrational, it is constant.

Choose \(n\) rows that are independent for one irrational \(\zeta/\pi\). Their minors of size \(n\), with signs, define a vector in \(\cP\) that depends analytically on \(\zeta\), is not identically zero, and solves all rows. Near a zero \(\zeta_0\) of this vector we divide by a power of \(\zeta-\zeta_0\). So there is a family of lines \([q(\zeta)]\) in \(\cP\), \(0<\zeta\le\frac\pi2\), with local analytic nonzero representatives \(q(\zeta)\), that consist of common solutions. For irrational \(\zeta/\pi\) near \(\frac12\) the line is spanned by the function \(Q\) of Step~1, and by continuity this holds for all \(\zeta\) near \(\frac\pi2\).

\emph{Step 3. The roots stay real, distinct and finite.} Let \((\zeta_*,\frac\pi2]\) be the largest interval on which there are continuous functions \(u_1<\dots<u_n\), symmetric, with \(F_\zeta(u_j)=j-\frac{n+1}2\) and \(Q\in[q(\zeta)]\). Suppose that \(\zeta_*>0\). For \(\zeta\) in a compact set \(|F_\zeta'|\) is bounded by a constant that does not depend on the \(u_j\). As \(F_\zeta(u_{j+1})-F_\zeta(u_j)=1\), the distances of the \(u_j\) are bounded below. Take a sequence \(\zeta\downarrow\zeta_*\) along which all \(u_j\) have limits in \([-\infty,\infty]\). Suppose that exactly the \(m\ge1\) largest tend to \(+\infty\). We add the equations for these \(j\). The terms \(v_\zeta(u_i-u_j)\) with both indices in this group cancel. With \(p_\zeta(+\infty)=\pi-\zeta\) and \(v_\zeta(+\infty)=\pi-2\zeta\) we get at \(\zeta=\zeta_*\)
\begin{equation*}
 \frac m{2\pi}\bigl\{N(\pi-\zeta)-(n-m)(\pi-2\zeta)\bigr\}=\sum_{j=n-m+1}^n\Bigl(j-\frac{n+1}2\Bigr)=\frac{m(n-m)}2 .
\end{equation*}
This says \(N=2(n-m)\), which is impossible because \(2n\le N\). By symmetry no \(u_j\) tends to \(-\infty\). So the limits are finite and distinct, they satisfy the equations at \(\zeta_*\), and the function \(Q\) built from them belongs to \([q(\zeta_*)]\). Its zeros are the points \(2\ii u_j\) modulo \(2\pi/\zeta_*\), and they are simple. So the limits do not depend on the sequence, and near \(\zeta_*\), on both sides, \(q(\zeta)\) has \(n\) zeros modulo \(2\pi/\zeta\) that depend analytically on \(\zeta\). They are purely imaginary for \(\zeta>\zeta_*\), hence also for \(\zeta<\zeta_*\) near \(\zeta_*\). The symmetry and the equations persist by analyticity. This contradicts the choice of \(\zeta_*\). So \(\zeta_*=0\).
\end{proof}

\begin{lemma}[The limit \(\Delta=-1\)]\label{lem:rationalTQ}
Let \(\zeta\to0\) along a sequence for which the numbers \(u_j\) of Lemma~\textup{\ref{lem:BAE}} converge to finite limits. We denote the limits again by \(u_j\), and put \(q(x)=\prod_{j=1}^n(x-2\ii u_j)\). Let \(\Lambda(x)\) be the polynomial with \(T(x)v_k=\Lambda(x)v_k\) for the matrices \(T(x)\) of Lemma~\textup{\ref{lem:family}}. Then
\begin{equation}\label{eq:TQrat}
 \Lambda(x)\,q(x)=(-1)^n\bigl\{(1+x)^N\,q(x-2)+(1-x)^N\,q(x+2)\bigr\}.
\end{equation}
If the \(u_j\) are distinct, then \eqref{eq:logL} and \eqref{eq:Eroots} hold.
\end{lemma}

\begin{proof}
For \(|x|<1\) the number \(\Lambda(x)\) is the largest eigenvalue of the block, because \(v_k>0\). The largest eigenvalue is a continuous function of the weights, so \(\Lambda_\zeta(x)\to\Lambda(x)\). Multiply \eqref{eq:TQ} by \((2/\zeta)^n\) and let \(\zeta\to0\). This gives \eqref{eq:TQrat} for \(|x|<1\), and hence for all \(x\), because both sides are polynomials. As the list of the \(u_j\) is symmetric, \(q(-x)=(-1)^nq(x)\).

\emph{The eigenvalue.} Let \(n\) be even. Then no \(u_j\) is zero, and \eqref{eq:TQrat} at \(x=0\) gives
\begin{equation*}
 \Lambda_k=\frac{2q(2)}{q(0)}=2\prod_j\frac{1-\ii u_j}{-\ii u_j}.
\end{equation*}
The factors for \(u_j\) and \(-u_j\) have the product \(1+u_j^{-2}\), and \eqref{eq:logL} follows. Let \(n\) be odd. Then exactly one \(u_j\) is zero, \(q(0)=0\), and we differentiate \eqref{eq:TQrat} at \(x=0\). Let \(G(x)=(1+x)^Nq(x-2)\). As \(q\) is odd, the second term in the braces is \(-G(-x)\), and it has the same derivative at \(0\) as \(G\). So \(\Lambda_k\,q'(0)=-2G'(0)\). Moreover, since the imaginary parts cancel by symmetry,
\begin{equation*}
 \frac{G'(0)}{q(-2)}=N-\sum_j\frac1{2(1+\ii u_j)}=N-\frac12\sum_j\frac1{1+u_j^2}=\frac\pi2F'(0),
\end{equation*}
because \(p'(0)=4\) and \(v'(x)=2/(1+x^2)\). With \(q(-2)=-q(2)\) and \(D=F'(0)\) we get
\begin{equation*}
 \Lambda_k=\pi D\,\frac{q(2)}{q'(0)}=2\pi D\prod_{u_j\ne0}\frac{1-\ii u_j}{-\ii u_j}.
\end{equation*}
The product is positive as before, and \(\Lambda_k>0\). So \(D>0\), and \eqref{eq:logL} follows.

\emph{The energy.} By Lemma~\ref{lem:family}(b), (c), \(\cE_k+\frac N4=\Lambda'(1)/\Lambda(1)\). At \(x=1\) the second term in \eqref{eq:TQrat} vanishes to the order \(N\ge2\), and \(q(\pm1)\ne0\). So
\begin{equation*}
 \cE_k+\frac N4=\frac N2+\frac{q'(-1)}{q(-1)}-\frac{q'(1)}{q(1)}=\frac N2-\sum_j\Bigl(\frac1{1+2\ii u_j}+\frac1{1-2\ii u_j}\Bigr)=\frac N2-\sum_j\frac2{4u_j^2+1},
\end{equation*}
and this is \eqref{eq:Eroots}.
\end{proof}

\bigskip
\noindent\textbf{Use of AI.} Anthropic's Claude developed the proofs, checked the inputs described in Section~\ref{ssec:inputs}, searched the literature and prepared the manuscript under the author's direction. Separate instances of Claude, which took no part in the writing, reviewed the proofs. These checks are not a substitute for review by a human referee. No human referee has checked this paper.

\end{document}